\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Lm}{L_2^{-}}
\newcommand{\cA}{\mathcal{A}}

\newcommand{\cP}{\mathcal{P}}

\newcommand{\cS}{\mathcal{S}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\fP}{\mathfrak{P}}
\newcommand{\fPb}{\overline{\mathfrak{P}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\li}{\operatorname{li}}
\newcommand{\gcmd}{\operatorname{gcmd}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\tn}[1]{\texttt{#1}}

\begin{document}

\title[Composites without quadratic Frobenius liars of Jacobi symbol $-1$]{Odd composites without
quadratic Frobenius liars of Jacobi symbol $-1$}

\author{Vincent Mele}
\email{math@mele.law}
\thanks{E-mail: \href{mailto:math@mele.law}{math@mele.law}. ORCID: \url{https://orcid.org/0009-0003-1099-9225}.}
\date{Preprint, version of 26 December 2026; not peer reviewed. DOI: \href{https://doi.org/10.5281/zenodo.25692668}{10.5281/zenodo.25692668}}


\begin{abstract}
For an odd composite $n$, Fiori and Shallue write $\Lm(n)$ for the number of monic quadratic polynomials
$f$ over $\Z/n\Z$ whose discriminant has Jacobi symbol $-1$ modulo $n$ and for which $n$ is a Frobenius
pseudoprime in the sense of Grantham, and they ask how often $\Lm(n)$ vanishes for $n<x$. From their
product formula for $\Lm(n)$ we derive an exact criterion for $\Lm(n)=0$. It shows that $\Lm(n)\ge1$ for
every odd composite $n\equiv3\pmod4$ and every one with $n\equiv2\pmod3$, the polynomials $x^2+1$ and
$x^2+x+1$ being liars, and that $\Lm(n)=0$ whenever $n\equiv1\pmod4$ and $3\mid n$. Let $Z(x)$ be the
number of odd composite $n\le x$ with $\Lm(n)=0$, and $V_1(x)$ the number of composite $n\le x$ with
$n\equiv1\pmod{12}$ and $\Lm(n)\ne0$. We prove, unconditionally, that $Z(x)=x/6-\pi(x;12,1)-V_1(x)+O(1)$
and that
\[
V_1(x)=x\exp\Bigl(-\bigl(\tfrac{\kappa_0}2+o(1)\bigr)\frac{\log\log x}{(\log\log\log x)^2}\Bigr),
\]
where $\kappa_0=9\ee^{-2\gamma}\prod_{\ell\ge5}\ell^2(\ell-3)/(\ell-1)^3=1.8020\ldots$, the product being
over primes and $\gamma$ being Euler's constant; the term $o(1)$ is ineffective.
So $\Lm(n)$ vanishes for asymptotically one third of the odd integers, and $x/6-Z(x)$ is asymptotic to
$V_1(x)$, which is smaller than $x$ by a factor that grows more slowly than any power of $\log x$. The
lower bound counts integers $n=qmP$, built from a free prime $q$ that grows with $x$ and a large prime $P$
in one residue class, with the help of Rankin's method; the upper bound conditions on the small prime
factors of $n+1$ and uses Brun's sieve, the fundamental lemma with Bombieri's theorem, and a large-deviation
bound. The exponent that our construction gives approaches the leading term very slowly, and a sketched
finer form, not claimed as proved, suggests that the true exponent does too; we quantify this, and we add a
census of the odd composites up to $5\cdot10^{10}$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

Let $n$ be an odd composite integer. Grantham \cite[Section~3]{Gra} defined a Frobenius pseudoprime with
respect to a monic polynomial; for quadratic polynomials his definition reads as follows (we state it in
the form of Fiori and Shallue \cite[Definition~6]{FS}). For monic $g_1,g_2,h\in(\Z/n\Z)[x]$ one writes
$\gcmd(g_1,g_2)=h$ if the ideal of $(\Z/n\Z)[x]$ generated by $g_1$ and $g_2$ is principal and generated by
$h$.

\begin{definition}[{\cite[Section~3]{Gra}, \cite[Definition~6]{FS}}]\label{def:frob}
Let $f\in\Z[x]$ be monic of degree $2$ with discriminant $\Delta$, and let $n$ be an odd composite. Then
$n$ is a \emph{degree-$2$ Frobenius pseudoprime with respect to $f$} if the following four conditions hold.
\begin{enumerate}[label=(\arabic*)]
\item (Integer divisibility) $\gcd(n,f(0)\Delta)=1$.
\item (Factorization) Let $F_1=\gcmd(x^n-x,f)$, $f_1=f/F_1$, $F_2=\gcmd(x^{n^2}-x,f_1)$ and
$f_2=f_1/F_2$. All these polynomials exist and $f_2=1$.
\item (Frobenius) $F_2(x)$ divides $F_2(x^n)$.
\item (Jacobi) $(-1)^S=(\Delta\mid n)$, where $S=\deg(F_2)/2$ and $(\Delta\mid n)$ is the Jacobi symbol.
\end{enumerate}
\end{definition}

The conditions depend only on $f$ modulo $n$. Following \cite[Section~3, Notation]{FS}, we write $\Lm(n)$
for the number of monic quadratic polynomials $f=x^2+ax+b$ with $a,b\in\Z/n\Z$ and $(\Delta\mid n)=-1$ for
which $n$ is a degree-$2$ Frobenius pseudoprime with respect to $f$; such an $f$ is a \emph{liar} for $n$.
Fiori and Shallue give an exact product formula for $\Lm(n)$ \cite[Theorem~16]{FS} (Theorem~\ref{thm:fs}
below), note that $\Lm(n)$ can vanish, for example $\Lm(9)=\Lm(21)=0$, describe families of $n$ with
$\Lm(n)=0$ \cite[Section~3.4]{FS}, and close with the question \cite[Section~7, p.~18]{FS}:
\begin{quote}
``It would be interesting to know how often $L_2^-(n)$ vanishes for $n<x$.''
\end{quote}
This paper answers the question: the vanishing set has density $1/6$ among all integers, and we determine
the size of the secondary term up to a factor $\exp(o(\log\log x/(\log\log\log x)^2))$.

\subsection{Results}

Write
\begin{align*}
Z(x)&=\#\{n\le x:\ n\text{ odd composite},\ \Lm(n)=0\},\\
V_1(x)&=\#\{n\le x:\ n\text{ composite},\ n\equiv1\ (\mathrm{mod}\ 12),\ \Lm(n)\ne0\}.
\end{align*}
Our first result describes $\Lm$ on the classes modulo $12$.

\begin{theorem}\label{thm:mod12}
Let $n$ be an odd composite.
\begin{enumerate}[label=(\roman*)]
\item If $n\equiv3\pmod4$, then $x^2+1$ is a liar for $n$; if $n\equiv2\pmod3$, then $x^2+x+1$ is a liar
for $n$. In either case $\Lm(n)\ge1$.
\item If $n\equiv1\pmod4$ and $3\mid n$, then $\Lm(n)=0$. In particular $\Lm(n)=0$ for every
$n\equiv9\pmod{12}$.
\item If $n$ is a square, or if $n\equiv1\pmod{12}$ and $7\mid n$, then $\Lm(n)=0$.
\end{enumerate}
\end{theorem}

So $\Lm(n)\ne0$ for every odd composite in the classes $3,5,7,11$ modulo $12$, $\Lm(n)=0$ in the class
$9$, and the class $1$ is mixed. Theorem~\ref{thm:mod12} follows from an exact criterion for
$\Lm(n)\ne0$ in terms of $v_2(n-1)$, $v_2(p-1)$ and the odd primes dividing $\gcd(n+1,p-1)$ and
$\gcd(n+1,p+1)$ for the primes $p\mid n$, with a parity condition (Theorem~\ref{thm:crit}). The class $1$
modulo $12$ carries the secondary term $V_1(x)$.

\begin{theorem}\label{thm:main}
\begin{enumerate}[label=(\roman*)]
\item For $x\ge1$, $Z(x)=x/6-\pi(x;12,1)-V_1(x)+O(1)$.
\item Let $\kappa_0=9\ee^{-2\gamma}\prod_{\ell\ge5}\ell^2(\ell-3)/(\ell-1)^3=1.8020\ldots$, the product
being over primes and $\gamma$ being Euler's constant. As $x\to\infty$,
\[
V_1(x)=x\exp\Bigl(-\bigl(\tfrac{\kappa_0}2+o(1)\bigr)\frac{\log\log x}{(\log\log\log x)^2}\Bigr).
\]
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:density}
As $x\to\infty$, $Z(x)=x/6+o(x)$, the number of odd composite $n\le x$ with $\Lm(n)\ne0$ is $x/3+o(x)$,
and
\[
\frac x6-Z(x)=(1+o(1))V_1(x)=x\exp\Bigl(-\bigl(\tfrac{\kappa_0}2+o(1)\bigr)\frac{\log\log x}{(\log\log\log
x)^2}\Bigr).
\]
\end{corollary}

Thus $\Lm(n)$ vanishes for asymptotically one third of the odd integers, and the set where it does not
vanish has density $1/3$ among all integers; only its part in the class $1$ modulo $12$ is thin, and it is
thinner than the whole class by a factor that tends to infinity more slowly than any power of $\log x$.

The proof of Theorem~\ref{thm:main}(ii) follows one picture. Fix $w$, and consider the $n\equiv1\pmod{12}$
with $v_2(n-1)=2$ for which $n+1$ is divisible by every prime $\ell\in[5,w]$; they make up a proportion
about $\ee^{-w}$ of all $n$. For such $n$ the local condition of Lemma~\ref{lem:local} excludes, among the
prime factors of $n$, only the primes $p\equiv3\pmod4$ for which no prime $\ell\in[5,w]$ divides $p^2-1$, a
set of primes of relative density $\frac12V_{[5,w]}$, where $V_{[5,w]}=\prod_{5\le\ell\le
w}(1-2/(\ell-1))\sim\kappa_0/(\log w)^2$ (Lemma~\ref{lem:kappa}); a typical $n$ has about $\log\log x$ prime
factors, and avoiding the excluded primes costs about $(\log x)^{-\frac12V_{[5,w]}}$. The best choice is
$w\approx\log\log x/(\log\log\log x)^3$. Section~\ref{sec:lower} turns this into a lower
bound, with a free prime factor $q$ that grows with $x$ and a large prime factor $P$ that adjusts the
residue class of $n$; Section~\ref{sec:upper} proves the matching upper bound by conditioning on the small
prime factors of $n+1$ and sieving. The convergence in Theorem~\ref{thm:main}(ii) is probably very slow
(Section~\ref{ss:size}, which rests on the sketch of Remark~\ref{rem:finer}): below
$x=\ee^{625}\approx10^{271.4}$ the best choice in this picture is to impose
no condition on $n+1$ at all, and at $\log\log x=10^8$ the exponent that the picture gives still exceeds
$(\kappa_0/2)\log\log x/(\log\log\log x)^2$ by a factor $2.9$.

\begin{remark}\label{rem:bpsw}
Fiori and Shallue remark \cite[Section~7]{FS} that the vanishing of $\Lm(n)$ described in their
Section~3.4 gives some heuristic evidence that the Baillie--PSW test is significantly more accurate than
other primality tests. Theorems~\ref{thm:mod12} and~\ref{thm:main}(ii) say the following about
Grantham's quadratic Frobenius test with Jacobi symbol $-1$ (not about the Baillie--PSW test itself). For
composite $n$ prime to $6$ in the classes $5,7,11$ modulo $12$ there is always at least one liar ($x^2+1$,
or $x^2+x+1$ and $x^2-x+1$; Remark~\ref{rem:roots}), while for all but $o(x)$ of the composite $n\le x$ in the class $1$ modulo $12$ there is
none: for those $n$ every $f$ with $(\Delta\mid n)=-1$ shows that $n$ is composite.
\end{remark}

\subsection{What is proved, and what is not}\label{ss:notproved}

\begin{enumerate}[label=(\roman*)]
\item Every result proved in this paper is unconditional. The finer form of Theorem~\ref{thm:main}(ii) and
its version for residue classes in Section~\ref{sec:remarks} are sketches and are not claimed as proved, and
Section~\ref{sec:census} is a computation.
\item Theorem~\ref{thm:main}(ii) determines the exponent only to first order. The term $o(1)$ is not made
explicit; Section~\ref{ss:size} indicates, through the sketch of Remark~\ref{rem:finer}, that it tends to
$0$ very slowly.
\item The rate at which the terms $o(1)$ and $o(x)$ in Theorem~\ref{thm:main}(ii) and
Corollary~\ref{cor:density} tend to $0$ is ineffective as proved here, since the proofs use Bombieri's
theorem and the Siegel--Walfisz theorem in forms whose constants are ineffective. We have not examined
whether effective versions can be obtained.
\item Nothing is asserted about the count $L_2^+(n)$ of liars with Jacobi symbol $+1$, about liars of
higher degree, or about the Baillie--PSW test.
\end{enumerate}

\subsection{What is due to whom}\label{ss:credit}

The definition is Grantham's \cite{Gra}. The question, the product formula (Theorem~\ref{thm:fs}) with its
local factors \cite[Lemmas~14, 15]{FS}, the examples $\Lm(9)=\Lm(21)=0$, the families of vanishing in
\cite[Section~3.4]{FS} and the liar $x^2+1$ for $n\equiv3\pmod4$ \cite[pp.~3--4]{FS} are due to Fiori and
Shallue. Their first general family of vanishing \cite[Section~3.4]{FS} consists of the $n=ps$ with
$\gcd(p,s)=1$, no odd prime $\ell\mid p^2-1$ dividing $n+1$, and $s\equiv1+2^r\pmod{2^{r+1}}$ where
$p\equiv1+2^r\pmod{2^{r+1}}$. It is contained in Corollary~\ref{cor:crit}(iii): for such $n$,
$v_2(n-1)\ge r+1>v_2(p-1)$ and $\gcd(n+1,p^2-1)$ is a power of $2$. For $p=3$ it consists of the
$n\equiv9\pmod{12}$ with $9\nmid n$, a set of density $1/18$; so Theorem~\ref{thm:mod12}(ii) for the $n$ with
$3\,\|\,n$ is already contained in \cite{FS}, which states no density. The criterion
(Theorem~\ref{thm:crit}) is a reorganisation of their formula; we did not find it stated in the
literature. 

The sieve results that we use are quoted from Halberstam and Richert \cite{HR}: Brun's upper bound
\cite[Theorem~2.2]{HR}, the fundamental lemma \cite[Theorem~2.5$'$]{HR}, Bombieri's theorem in the
averaged form \cite[Lemma~3.5]{HR}, and the Brun--Titchmarsh inequality \cite[Theorem~3.7]{HR}. The
Siegel--Walfisz theorem and Mertens' formulae are used as stated by Iwaniec and Kowalski
\cite[(2.15), (2.16), (5.77)]{IK}. Lemmas~\ref{lem:rankin-low} and~\ref{lem:rankin-up} use the device,
going back to Rankin \cite{Ran}, of bounding a sum over integers with restricted prime factors by the
value of a Dirichlet series at a point slightly to the left of~$1$.

We have not found in the literature an answer to the question of Fiori and Shallue, nor the density
$1/6$, nor the order of $V_1(x)$. The search behind this sentence was limited: the five works that one
citation index lists as citing \cite{FS} (two other indexes list subsets of them), whose abstracts were
read and, for the one paper on Baillie--PSW, the passage that cites \cite{FS}; generic searches of the web
and of a citation index, among them five searches for the problem and for counting functions of the shape
$x\exp(-c\log\log x/(\log\log\log x)^2)$, read through their lists of results only; and the On-Line
Encyclopedia of Integer Sequences, for the sequence of odd composites with $\Lm(n)=0$. A result stated only
inside another paper would not have been found. It is not a systematic review.

\subsection{Plan of the paper}
Section~\ref{sec:crit} derives the criterion from the formula of Fiori and Shallue and proves
Theorem~\ref{thm:mod12}. Section~\ref{sec:density} proves Theorem~\ref{thm:main}(i) and
Corollary~\ref{cor:density}. Section~\ref{sec:tools} collects the analytic tools, and
Sections~\ref{sec:lower} and~\ref{sec:upper} prove the lower and the upper bound in
Theorem~\ref{thm:main}(ii). Section~\ref{sec:remarks} contains remarks and questions, among them a sketch of
a finer form, and Section~\ref{sec:census} the numerical work.

\subsection*{Notation}
The letters $p$, $q$, $\ell$ denote primes. For an integer $m\ne0$ and a prime $\ell$, $v_\ell(m)$ is the
exponent of $\ell$ in $m$, and $\nu(m)$ is the number of distinct prime factors of $m$; the letter
$\omega$ is reserved for the sieve function of Section~\ref{sec:tools}, and $\varphi$ is Euler's function.
We write $\pi(x;q,a)$ for the number of primes $p\le x$ with $p\equiv a\pmod q$, and $\li
x=\int_2^x\mathrm{d}t/\log t$. For a set $\cP$ of primes, $\langle\cP\rangle$ is the set of positive
integers all of whose prime factors lie in $\cP$ (it contains~$1$), and $P^+(d)$ is the largest prime factor
of $d$ ($P^+(1)=1$). For a finite set $R$ of primes $\ell\ge5$ we put
\[
V_R=\prod_{\ell\in R}\Bigl(1-\frac2{\ell-1}\Bigr)\qquad(V_\emptyset=1),
\]
and for real $z$ we write $[5,z]$ and $[5,z)$ also for the sets of primes in these intervals. From
Section~\ref{sec:lower} on, $\cL=\log\log x$ (the letter $L$ is one of Halberstam and Richert's constants). For an odd composite $n=\prod_{p\mid n}p^{r_p}$ we put
\[
s=s(n)=v_2(n-1),\qquad O=\{p\mid n:\ r_p\text{ odd}\},\qquad E=\{p\mid n:\ r_p\text{ even}\}.
\]

\section{The criterion}\label{sec:crit}

For a prime $p$ dividing the odd composite $n$ put
\begin{gather*}
a_p=\gcd(n-1,p-1),\qquad A_p=\gcd(n^2-1,p-1),\\
G_p=\gcd(n^2-1,p^2-1,n-p),\qquad u_p=\tfrac12(A_p-a_p),\qquad v_p=\tfrac12(G_p-a_p).
\end{gather*}
Since $a_p$ divides $n^2-1$, $p^2-1$ and $n-p=(n-1)-(p-1)$, it divides $A_p$ and $G_p$; all three numbers
are even, so $u_p$ and $v_p$ are non-negative integers.

\begin{theorem}[{Fiori and Shallue \cite[Theorem~16, with Lemmas~14 and~15]{FS}}]\label{thm:fs}
For every odd composite $n=\prod_{p\mid n}p^{r_p}$,
\[
\Lm(n)=\frac12\prod_{p\mid n}(u_p+v_p)-\frac12\prod_{p\in E}(u_p+v_p)\prod_{p\in O}(u_p-v_p).
\]
\end{theorem}

In \cite{FS} the local factors are written $L_2^{-+}(n,p)=u_p$ (Lemma~14, the roots of $f$ lie in
$\Z/p^r\Z$) and $L_2^{--}(n,p)=v_p$ (Lemma~15, they do not); the theorem holds for every odd composite
$n$, prime powers included, and Fiori and Shallue make no exception for $p=3$. For a prime $n=p$ the same
expression equals $v_p=p(p-1)/2$, the number of liars of a prime with Jacobi symbol $-1$ \cite[p.~2]{FS}.

\begin{lemma}\label{lem:expand}
For every odd composite $n$,
\[
\Lm(n)=\prod_{p\in E}(u_p+v_p)\sum_{\substack{S\subseteq O\\ |S|\ \mathrm{odd}}}\ \prod_{p\in S}v_p\prod_{p\in
O\setminus S}u_p .
\]
In particular $\Lm(n)$ is a sum of non-negative integers.
\end{lemma}

\begin{proof}
Expanding over the set $S$ of the primes of $O$ at which $v_p$ is chosen,
$\prod_{p\in O}(u_p+v_p)-\prod_{p\in O}(u_p-v_p)=\sum_{S\subseteq O}(1-(-1)^{|S|})\prod_{p\in S}v_p
\prod_{p\in O\setminus S}u_p$, which is twice the sum over the odd $S$. Multiply by $\frac12\prod_{p\in
E}(u_p+v_p)$ and use Theorem~\ref{thm:fs}.
\end{proof}

\begin{lemma}[local factors]\label{lem:local}
Let $n$ be an odd composite, $s=v_2(n-1)$, and $p$ a prime dividing $n$. Then
\begin{enumerate}[label=(\alph*)]
\item $u_p>0$ if and only if $v_2(p-1)>s$ or some odd prime divides $\gcd(n+1,p-1)$;
\item $v_p>0$ if and only if $v_2(p-1)=s$ or some odd prime divides $\gcd(n+1,p+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $a_p$ divides $A_p$ and $G_p$, we have $u_p>0$ (resp.\ $v_p>0$) if and only if
$v_\ell(A_p)>v_\ell(a_p)$ (resp.\ $v_\ell(G_p)>v_\ell(a_p)$) for some prime $\ell$. Note that $p\nmid
n^2-1$, and that an odd prime divides at most one of $n-1$, $n+1$ and at most one of $p-1$, $p+1$.

\emph{Odd $\ell$, part (a).} Here $v_\ell(A_p)=\min(v_\ell(n^2-1),v_\ell(p-1))$ and
$v_\ell(a_p)=\min(v_\ell(n-1),v_\ell(p-1))$. If $\ell\nmid n+1$ then $v_\ell(n^2-1)=v_\ell(n-1)$ and the two
agree. If $\ell\mid n+1$ then $v_\ell(a_p)=0$, and $v_\ell(A_p)>0$ if and only if $\ell\mid p-1$.

\emph{Odd $\ell$, part (b).} Here $v_\ell(G_p)=\min(v_\ell(n^2-1),v_\ell(p^2-1),v_\ell(n-p))$. If
$\ell\nmid p^2-1$ both valuations vanish. Suppose $\ell\mid p-1$, so that $v_\ell(p^2-1)=v_\ell(p-1)$.
If $\ell\mid n-1$, then $v_\ell(n^2-1)=v_\ell(n-1)$ and $v_\ell(n-p)\ge\min(v_\ell(n-1),v_\ell(p-1))$, so
$v_\ell(G_p)=\min(v_\ell(n-1),v_\ell(p-1))=v_\ell(a_p)$; if $\ell\mid n+1$, then $n-p\equiv-2\pmod\ell$ and
$v_\ell(G_p)=0=v_\ell(a_p)$; if $\ell\nmid n^2-1$ both vanish. Suppose $\ell\mid p+1$, so that
$v_\ell(a_p)=0$. If $\ell\nmid n^2-1$ then $v_\ell(G_p)=0$. If $\ell\mid n-1$ then $n-p\equiv2\pmod\ell$
and $v_\ell(G_p)=0$. If $\ell\mid n+1$, then $n-p=(n+1)-(p+1)$ gives $v_\ell(G_p)=\min(v_\ell(n+1),
v_\ell(p+1))>0$. So an odd $\ell$ contributes to (b) exactly when $\ell\mid\gcd(n+1,p+1)$.

\emph{The prime $2$.} Put $e=v_2(p-1)$ and $t=v_2(n+1)$; then $\min(s,t)=1$, $v_2(a_p)=\min(s,e)$ and
$v_2(n^2-1)=s+t\ge s+1$. For (a), $v_2(A_p)=\min(s+t,e)$, which equals $e=v_2(a_p)$ if $e\le s$ and is at
least $s+1>v_2(a_p)$ if $e>s$. For (b) there are four cases. If $n\equiv p\equiv1\pmod4$, then $t=1$,
$v_2(p+1)=1$ and $v_2(G_p)=\min(s+1,e+1,v_2(n-p))$; if $e\ne s$ then
$v_2(n-p)=v_2((n-1)-(p-1))=\min(s,e)$ and $v_2(G_p)=v_2(a_p)$, while if $e=s$ then $v_2(n-p)\ge s+1$ and
$v_2(G_p)=s+1>s$. If $n\equiv p\equiv3\pmod4$, then $e=s=1$, $4$ divides $(n+1)-(p+1)=n-p$, and
$v_2(G_p)\ge2>1=v_2(a_p)$. If $n\not\equiv p\pmod4$, then $e\ne s$ (one of them is $1$, the other at least
$2$), $n-p\equiv2\pmod4$, and $v_2(G_p)=1=v_2(a_p)$. So $2$ contributes to (b) exactly when $e=s$.
\end{proof}

\begin{theorem}[criterion]\label{thm:crit}
Let $n$ be an odd composite. Then $\Lm(n)\ne0$ if and only if
\begin{enumerate}[label=(\alph*)]
\item $u_p+v_p>0$ for every prime $p\mid n$, and
\item some $p\in O$ has $u_p>0$ and $v_p>0$, or the number of $p\in O$ with $v_p>0$ is odd.
\end{enumerate}
\end{theorem}

Here $u_p>0$ and $v_p>0$ are read off from Lemma~\ref{lem:local}. We call a prime $p\in O$ \emph{free} if
$u_p>0$ and $v_p>0$, \emph{in} if $v_p>0=u_p$, and \emph{out} if $u_p>0=v_p$. Condition (b) fails for every
square $n$, since then $O=\emptyset$.

\begin{proof}
By Lemma~\ref{lem:expand}, $\Lm(n)\ne0$ if and only if every factor $u_p+v_p$ with $p\in E$ is positive and
there is an odd set $S\subseteq O$ with $v_p>0$ for $p\in S$ and $u_p>0$ for $p\in O\setminus S$. Such an
$S$ must contain every in-prime and no out-prime, and needs $u_p+v_p>0$ at every $p\in O$. If (a) holds,
the free primes may be put in $S$ or not at will: if there is one, $S$ can be given either parity; if there
is none, $S$ is the set of in-primes, which is the set of $p\in O$ with $v_p>0$. This proves the theorem.
\end{proof}

\begin{corollary}\label{cor:crit}
Let $n$ be an odd composite and $s=v_2(n-1)$.
\begin{enumerate}[label=(\roman*)]
\item If $n\equiv3\pmod4$, then $\Lm(n)\ge1$.
\item If $n\equiv2\pmod3$, then $\Lm(n)\ge1$.
\item If $n\equiv1\pmod4$ and $n$ has a prime factor $p$ with $v_2(p-1)<s$ such that $\gcd(n+1,p^2-1)$ is a
power of $2$, then $\Lm(n)=0$. This applies to $p=3$ whenever $n\equiv1\pmod4$ and $3\mid n$, and to $p=7$
whenever $n\equiv1\pmod{12}$ and $7\mid n$.
\item If $n$ is a square, then $\Lm(n)=0$. If $n=p^k$ with $k\ge3$ odd, then $\Lm(n)=v_p>0$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) Here $s=1$. A prime $p\equiv3\pmod4$ dividing $n$ has $v_2(p-1)=1=s$, so $v_p>0$; a prime
$p\equiv1\pmod4$ has $v_2(p-1)\ge2>s$, so $u_p>0$. Thus (a) holds. If some $p\in O$ is free, (b) holds.
Otherwise the $p\in O$ with $v_p>0$ are exactly the $p\in O$ with $p\equiv3\pmod4$, and their number is odd
because $n\equiv\prod_{p\in O}p\equiv3\pmod4$ (an even power of an odd prime is $\equiv1\pmod4$). So (b)
holds.

(ii) Here $3\nmid n$ and $3\mid n+1$. A prime $p\equiv1\pmod3$ dividing $n$ has $3\mid\gcd(n+1,p-1)$, so
$u_p>0$; a prime $p\equiv2\pmod3$ has $3\mid\gcd(n+1,p+1)$, so $v_p>0$. Thus (a) holds, and as in (i), if no
prime of $O$ is free, the $p\in O$ with $v_p>0$ are the $p\in O$ with $p\equiv2\pmod3$, whose number is odd
because $n\equiv\prod_{p\in O}p\equiv2\pmod3$.

(iii) At such a $p$ we have $v_2(p-1)\ne s$ and $v_2(p-1)\not>s$, and no odd prime divides $\gcd(n+1,p-1)$
or $\gcd(n+1,p+1)$; by Lemma~\ref{lem:local}, $u_p=v_p=0$ and (a) fails. For $p=3$: $v_2(2)=1<s$ and
$\gcd(n+1,8)$ is a power of $2$. For $p=7$: $v_2(6)=1<s$, the only odd prime factor of $48$ is $3$, and
$3\nmid n+1$ since $n\equiv1\pmod3$.

(iv) For a square, (b) fails. Let $n=p^k$ with $k\ge3$ odd. Then $p^k-1=(p-1)(p^{k-1}+\dots+1)$ and the
second factor is a sum of $k$ odd numbers, hence odd; so $s=v_2(p-1)$ and $v_p>0$. An odd prime $\ell\mid
p-1$ has $p^k+1\equiv2\pmod\ell$, so $u_p=0$ by Lemma~\ref{lem:local}. Lemma~\ref{lem:expand} with
$E=\emptyset$ and $O=\{p\}$ gives $\Lm(n)=v_p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mod12}]
Parts (ii) and (iii) are Corollary~\ref{cor:crit}(iii), (iv). For (i), Corollary~\ref{cor:crit}(i), (ii)
give $\Lm(n)\ge1$; we check the two liars against Definition~\ref{def:frob} directly. Let
$R=(\Z/n\Z)[x]/(f)$.

Let $n\equiv3\pmod4$ and $f=x^2+1$, so $\Delta=-4$ and $(\Delta\mid n)=(-1\mid n)=-1$, and
$\gcd(n,f(0)\Delta)=\gcd(n,4)=1$. In $R$ we have $x^4=1$, hence $x^n=x^3=-x$, and $x^n-x=-2x$ is a unit of
$R$ (as $x\cdot(-x)=1$ and $2$ is a unit); so the ideal $(x^n-x,f)$ is the whole ring and $F_1=1$, $f_1=f$.
Also $x^{n^2}=(-x)^n=-x^n=x$, so $f$ divides $x^{n^2}-x$, $F_2=f$ and $f_2=1$. Next $f(x^n)=x^2+1=0$ in
$R$, which is the Frobenius condition, and $S=1$ gives $(-1)^S=-1=(\Delta\mid n)$.

Let $n\equiv2\pmod3$ and $f=x^2+x+1$, so $\Delta=-3$, $(\Delta\mid n)=(-3\mid n)=(n\mid3)=-1$ by quadratic
reciprocity for the Jacobi symbol, and $\gcd(n,3)=1$. In $R$ we have $x^3=1$, so $x^n=x^2$ and
$x^n-x=x(x-1)$; here $x$ is a unit and $(x-1)(x+2)=x^2+x-2=-3$ in $R$, so $x-1$ is a unit, and as before
$F_1=1$. Since $n^2\equiv1\pmod3$, $x^{n^2}=x$, so $F_2=f$ and $f_2=1$. Finally $f(x^n)=x^4+x^2+1=x+x^2+1=0$
in $R$, and $S=1$.
\end{proof}

\begin{remark}\label{rem:parity}
The parity clause (b) is needed. The first odd composites at which (a) holds and $\Lm(n)=0$ are
\begin{gather*}
26809=17\cdot19\cdot83,\qquad 34969=11^2\cdot17^2,\\
41005=5\cdot59\cdot139,\qquad 46189=11\cdot13\cdot17\cdot19 .
\end{gather*}
For $26809$ we have $s=3$ and $n+1=2\cdot5\cdot7\cdot383$: the prime $17$ is out ($v_2(16)=4>3$, and
$\gcd(n+1,18)=2$), while $19$ and $83$ are in ($5\mid\gcd(n+1,20)$ and $7\mid\gcd(n+1,84)$). There are two
in-primes and no free prime, and the two products of Theorem~\ref{thm:fs} cancel. The numbers $41005$ and
$46189$ have two in-primes and no free prime as well, and $34969$ is a square. Up to $10^9$ there are
$190\,409$ odd composites, squares excluded, at which (a) holds and $\Lm(n)=0$, and $444$ squares at
which (a) holds (Table~\ref{tab:census}).
\end{remark}

\begin{remark}\label{rem:roots}
The two liars of Theorem~\ref{thm:mod12}(i) are the minimal polynomials of $i$ and of a primitive cube root
of unity $\zeta$. If $n\equiv3\pmod4$ then $i^n=-i$, and if $n\equiv2\pmod3$ then $\zeta^n=\zeta^2$: in
both cases $x\mapsto x^n$ exchanges the two roots, which is what Definition~\ref{def:frob} asks of a liar
with Jacobi symbol $-1$ (this is the computation in the proof of Theorem~\ref{thm:mod12}(i)). The fields
$\mathbb{Q}(i)$ and $\mathbb{Q}(\sqrt{-3})$ are the only quadratic fields that contain roots of unity other
than $\pm1$. This explains, as a heuristic and not as a theorem, why exactly the classes $3\pmod4$ and
$2\pmod3$ are those in which $\Lm$ never vanishes. The same computation shows that $x^2-x+1$, the minimal
polynomial of the primitive sixth root of unity $\xi=-\zeta$, is a liar for every odd composite
$n\equiv2\pmod3$: such $n$ are $\equiv5\pmod6$, so $\xi^n=\xi^{-1}=1-\xi$ is the other root. We expect that
$x^2+1$, $x^2+x+1$ and $x^2-x+1$ are the only monic quadratic polynomials that are liars for every odd
composite $n$ of a residue class with $(\Delta\mid n)=-1$, but we have not proved this.
\end{remark}

\section{The density identity}\label{sec:density}

\begin{proposition}\label{prop:density}
For $x\ge3$,
\begin{multline*}
Z(x)=\#\{n\le x:\ n\equiv9\ (12)\}+\#\{n\le x:\ n\equiv1\ (12)\}\\-1-\pi(x;12,1)-V_1(x),
\end{multline*}
so that $Z(x)=x/6-\pi(x;12,1)-V_1(x)+O(1)$. The number $V^*(x)$ of odd composite $n\le x$ with
$\Lm(n)\ne0$ is $V^*(x)=x/3-\pi(x)+\pi(x;12,1)+V_1(x)+O(1)$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:mod12}(i), no odd composite in the classes $3,5,7,11$ modulo $12$ is counted by $Z$.
Every $n\equiv9\pmod{12}$ is composite (as $3\mid n$ and $n>3$) and is counted, by
Theorem~\ref{thm:mod12}(ii). In the class $1$ the composites number $\#\{n\le x:n\equiv1\ (12)\}-1-
\pi(x;12,1)$ (the $-1$ removes $n=1$), and $V_1(x)$ of them are not counted. The odd composites in the
classes $3,5,7,11$ number $\#\{n\le x:n\equiv3,5,7,11\ (12)\}-(\pi(x)-1-\pi(x;12,1))$, and all of them
have $\Lm(n)\ne0$. Each class modulo $12$ has $x/12+O(1)$ elements up to $x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(i) and Corollary~\ref{cor:density}]
Theorem~\ref{thm:main}(i) is Proposition~\ref{prop:density}. The corollary uses part (ii) of
Theorem~\ref{thm:main}, proved in Sections~\ref{sec:lower} and~\ref{sec:upper}. By part (ii),
$V_1(x)=o(x)$, and $\pi(x;12,1)\le\pi(x)=o(x)$; so $Z(x)=x/6+o(x)$ and $V^*(x)=x/3+o(x)$. Finally
$x/6-Z(x)=V_1(x)+\pi(x;12,1)+O(1)$, and $\pi(x)\ll x/\log x=o(V_1(x))$, since part (ii) gives
$V_1(x)\ge x(\log x)^{-1/2}$ for large $x$.
\end{proof}

At $x=10^9$ the census (Table~\ref{tab:census}) gives $V_1(x)=18\,770\,580$, and with
$\pi(10^9;12,1)=12\,710\,866$ the identity reads $83\,333\,333+(83\,333\,334-1-12\,710\,866)-18\,770\,580
=135\,185\,220=Z(10^9)$.

\section{Analytic tools}\label{sec:tools}

\subsection{Results quoted}\label{ss:hr}

We use the notation of \cite[Chapter~1]{HR}. Let $\cA$ be a finite sequence of integers, not necessarily
distinct \cite[p.~14]{HR}, $\fP$ a set of primes and $\fPb$ the set of the other primes, $P(z)=\prod_{p<z,\,
p\in\fP}p$, $S(\cA;\fP,z)=\#\{a\in\cA:(a,P(z))=1\}$ and $\cA_d=\{a\in\cA:d\mid a\}$. One chooses $X>1$ and
a multiplicative function $\omega$ on squarefree integers with $\omega(p)=0$ for $p\in\fPb$, and puts
\cite[(4.12)--(4.16), p.~28]{HR}
\[
R_d=|\cA_d|-\frac{\omega(d)}{d}X\quad(\mu(d)\ne0),\qquad W(z)=\prod_{p<z}\Bigl(1-\frac{\omega(p)}p\Bigr).
\]
The conditions on $\omega$ and $R_d$ that we need are the following, with constants $A_1,A_2,L,A_0'\ge1$,
$\kappa>0$ and $0<\alpha\le1$ \cite[pp.~29, 30, 52, 64]{HR}:
\begin{itemize}
\item[$(\Omega_1)$] $0\le\omega(p)/p\le1-1/A_1$ for every prime $p$;
\item[$(\Omega_2(\kappa))$] $\sum_{w\le p<z}\omega(p)\log p/p\le\kappa\log(z/w)+A_2$ for $2\le w\le z$;
\item[$(R)$] $|R_d|\le\omega(d)$ for $\mu(d)\ne0$, $(d,\fPb)=1$;
\item[$(R_0)$] $|R_d|\le L(X\log X/d+1)A_0'^{\,\nu(d)}$ for $\mu(d)\ne0$, $(d,\fPb)=1$;
\item[$(R_1(\kappa,\alpha))$] for every $U\ge1$ there is $C_0>0$ such that
\[
\sum_{\substack{d<X^\alpha\log^{-C_0}X\\ (d,\fPb)=1}}\mu^2(d)|R_d|=O_U\Bigl(\frac{X}{\log^{\kappa+U}X}\Bigr).
\]
\end{itemize}

\begin{lemma}[{\cite[Theorem~2.2, (5.1), p.~68]{HR}}]\label{lem:brun}
Assume $(\Omega_1)$, $(\Omega_2(\kappa))$ and $(R)$. For every $A>0$ and $z\le X^A$,
$S(\cA;\fP,z)\le B_5XW(z)$, where $B_5$ depends only on $A$, $A_1$, $A_2$ and $\kappa$.
\end{lemma}

\begin{lemma}[{\cite[Theorem~2.5$'$, p.~83]{HR}}]\label{lem:fl}
Assume $(\Omega_1)$, $(\Omega_2(\kappa))$, $(R_0)$ and $(R_1(\kappa,\alpha))$. Let $X\ge z$ and
$u=\log X/\log z$. Then
\begin{multline*}
S(\cA;\fP,z)=XW(z)\Bigl\{1+O\Bigl(\exp\bigl\{-\alpha u\bigl(\log u-\log\log3u-\log(\kappa/\alpha)-2\bigr)
\bigr\}\Bigr)\\+O_U\bigl(L\log^{-U}X\bigr)\Bigr\},
\end{multline*}
where the $O$-constants depend only on $U$, $A_0'$, $A_1$, $A_2$, $\kappa$, $\alpha$ and the constants in
$(R_1(\kappa,\alpha))$.
\end{lemma}

Halberstam and Richert give a condensed proof; we use Lemma~\ref{lem:fl} only with $u$ and $z$ tending to
infinity.

For integers $q\ge1$ and real $x\ge2$ put \cite[(3.41), p.~22; (6.8), p.~115]{HR}
\[
E(x,q)=\max_{2\le y\le x}\ \max_{(l,q)=1}\Bigl|\pi(y;q,l)-\frac{\li y}{\varphi(q)}\Bigr| .
\]

\begin{lemma}[{\cite[Lemma~3.5, (6.9), pp.~115--116]{HR}}]\label{lem:bv}
Let $h$ and $k$ be positive integers with $k\le\log^Ax$. For every $U_1>0$ there is
$C_1=C_1(U_1,h,A)>0$ such that
\[
\sum_{d<x^{1/2}/(k\log^{C_1}x)}\mu^2(d)h^{\nu(d)}E(x,dk)=O_{U_1,h,A}\Bigl(\frac{x}{\varphi(k)
\log^{U_1}x}\Bigr).
\]
\end{lemma}

Halberstam and Richert derive Lemma~\ref{lem:bv} from Bombieri's theorem \cite[Lemma~3.3]{HR}.

\begin{lemma}[{\cite[Theorem~3.7, (4.5), with $y=x$, p.~107]{HR}}]\label{lem:bt}
For integers $k,l$ and real $x$ with $1\le k<x$ and $(k,l)=1$, $\pi(x;k,l)<3x/(\varphi(k)\log(x/k))$.
\end{lemma}

\begin{lemma}[{Siegel--Walfisz; \cite[Corollary~5.29, (5.77), p.~124]{IK}}]\label{lem:sw}
Let $q\ge1$ and $A>0$. For every $x\ge2$ and every $a$ with $(a,q)=1$,
\[
\pi(x;q,a)=\frac{\mathrm{Li}(x)}{\varphi(q)}+O\Bigl(\frac x{(\log x)^A}\Bigr),
\]
the implied constant depending only on $A$; here $\mathrm{Li}(x)=\li x+\mathrm{Li}(2)$ \cite[(2.2)]{IK}.
\end{lemma}

Iwaniec and Kowalski note that these implied constants are ineffective.

We also use \cite[(3.2), p.~52]{HR}: $\sum_{w\le p\le z}\log p/p\le\log(z/w)+1$ for $2\le w\le z$;
Mertens' formulae \cite[(2.15), (2.16), p.~34]{IK}: $\sum_{p\le x}1/p=\log\log x+\beta+O(1/\log x)$ for a
constant $\beta$, and $\prod_{p\le x}(1-1/p)=\ee^{-\gamma}(\log x)^{-1}\{1+O(1/\log x)\}$; and the bound
$\pi(t)<3t/\log t$ for $t>1$, which is the case $k=1$ of Lemma~\ref{lem:bt}. The last gives
\begin{equation}\label{eq:cheb}
\log\prod_{\ell\in[5,w]}\ell\le\pi(w)\log w<3w\qquad(w>1).
\end{equation}

\subsection{Auxiliary lemmas}

For $z>5$ put $V(z)=V_{[5,z)}=\prod_{5\le\ell<z}(1-2/(\ell-1))$.

\begin{lemma}\label{lem:kappa}
$(\log z)^2V(z)\to\kappa_0$ as $z\to\infty$, where $\kappa_0=9\ee^{-2\gamma}\prod_{\ell\ge5}
\ell^2(\ell-3)/(\ell-1)^3$. Numerically $\kappa_0=1.8020\ldots$ and $\kappa_0/2=0.9010\ldots$.
\end{lemma}

\begin{proof}
For $\ell\ge5$, $1-2/(\ell-1)=(\ell-3)/(\ell-1)=(1-1/\ell)^2\cdot\ell^2(\ell-3)/(\ell-1)^3$, and
$\ell^2(\ell-3)/(\ell-1)^3=1-(3\ell-1)/(\ell-1)^3$ lies in $(0,1)$ and is $1+O(\ell^{-2})$, so the product
over $\ell\ge5$ converges to a positive limit. By Mertens' formula,
$\prod_{5\le\ell<z}(1-1/\ell)=3\prod_{\ell<z}(1-1/\ell)\sim3\ee^{-\gamma}/\log z$ (the factor at $\ell=z$,
if $z$ is prime, tends to $1$). Squaring and multiplying gives the limit. The numerical value is computed
from the product over $\ell<10^7$, which gives $1.8020500\ldots$; the remaining factors lie in $(0,1)$ and
change the product by a relative amount less than $4\cdot10^{-7}$, so that $1.802049<\kappa_0<1.802051$
(Section~\ref{sec:census}).
\end{proof}

\begin{lemma}\label{lem:bt-sum}
For every prime $\ell\ge5$ and real $y\ge3$,
\[
\sum_{\substack{p\le y\\ p\equiv\pm1\ (\mathrm{mod}\ \ell)}}\frac1p\le\frac{12\,(2+\log\ell+\log\log
y)}{\ell-1}.
\]
\end{lemma}

\begin{proof}
Fix $\epsilon\in\{1,-1\}$. The primes $p\equiv\epsilon\pmod\ell$ with $p\le\ell^2$ are of the form
$p=k\ell+\epsilon$ with $1\le k\le\ell$, and $1/p\le1/(k\ell-1)\le2/(k\ell)$; their contribution is at most
$(2/\ell)\sum_{k\le\ell}1/k\le2(1+\log\ell)/\ell$. If $y>\ell^2$, then for $t\ge\ell^2$ we have
$\log(t/\ell)\ge\frac12\log t$, and Lemma~\ref{lem:bt} with $k=\ell$ gives $\pi(t;\ell,\epsilon)\le
6t/((\ell-1)\log t)$. By partial summation,
\begin{align*}
\sum_{\substack{\ell^2<p\le y\\ p\equiv\epsilon\,(\ell)}}\frac1p
&=\frac{\pi(y;\ell,\epsilon)}y-\frac{\pi(\ell^2;\ell,\epsilon)}{\ell^2}+\int_{\ell^2}^y\frac{\pi(t;\ell,\epsilon)}{t^2}\,\mathrm{d}t\\
&\le\frac6{\ell-1}\Bigl(\frac1{\log y}+\int_{\ell^2}^y\frac{\mathrm{d}t}{t\log t}\Bigr)
\le\frac{6(1+\log\log y)}{\ell-1},
\end{align*}
since $\log\log\ell^2>0$. Adding the two signs gives at most
$4(1+\log\ell)/\ell+12(1+\log\log y)/(\ell-1)$, which is at most the stated bound.
\end{proof}

\begin{lemma}[Rankin's method, lower form]\label{lem:rankin-low}
There is an absolute $y_0$ such that for every set $\cP$ of primes and every $y\ge y_0$,
\[
\sum_{\substack{m\le y\\ m\in\langle\cP\rangle}}\frac1m\ \ge\ \frac12\prod_{\substack{p\in\cP\\
p\le y^{1/6}}}\Bigl(1-\frac1p\Bigr)^{-1}.
\]
\end{lemma}

\begin{proof}
Let $v=y^{1/6}$, $\sigma=1/\log v$, $\cP'=\cP\cap[2,v]$ and $H=\prod_{p\in\cP'}(1-1/p)^{-1}=\sum_{m\in\langle
\cP'\rangle}1/m$; take $y_0=5^{60}$, so that $v\ge5^{10}$. For $p\le v$ put $t=\sigma\log p\in(0,1]$; then
$p^\sigma-1=\ee^t-1\le(\ee-1)t$. Also $1-p^{\sigma-1}\ge0.4$: for $p\ge7$ because $p^\sigma\le\ee$, and for
$p\le5$ because $p^\sigma\le5^\sigma\le\ee^{1/10}<1.2$. Hence
\[
\frac{1-1/p}{1-p^{\sigma-1}}=1+\frac{p^{\sigma-1}-p^{-1}}{1-p^{\sigma-1}}\le1+\frac{(\ee-1)\sigma\log p}{0.4\,p}
\le\exp\Bigl(4.3\,\sigma\frac{\log p}p\Bigr),
\]
and, by \cite[(3.2)]{HR}, $\prod_{p\le v}(1-1/p)/(1-p^{\sigma-1})\le\exp(4.3\sigma(\log v+1))\le\ee^{4.6}$.
Therefore
\[
\sum_{\substack{m\in\langle\cP'\rangle\\ m>y}}\frac1m\le\sum_{m\in\langle\cP'\rangle}\frac1m\Bigl(\frac
my\Bigr)^{\sigma}=y^{-\sigma}\prod_{p\in\cP'}\bigl(1-p^{\sigma-1}\bigr)^{-1}\le\ee^{-6}\ee^{4.6}H<\frac H2,
\]
and the sum in the lemma is at least $\sum_{m\in\langle\cP'\rangle,\,m\le y}1/m>H/2$.
\end{proof}

\begin{lemma}[Rankin's method, upper form]\label{lem:rankin-up}
There is an absolute $z_0$ such that for $z\ge z_0$ and $Y\ge z$, with $u=\log Y/\log z$,
\[
\sum_{\substack{d>Y\\ P^+(d)\le z}}\frac1d\le200\,\ee^{-u}\log z .
\]
\end{lemma}

\begin{proof}
With $\sigma=1/\log z$ and $z\ge5^{10}$, the argument of the previous proof (with $v=z$ and $\cP$ the set of
all primes) gives $\sum_{d>Y,\,P^+(d)\le z}1/d\le Y^{-\sigma}\prod_{p\le z}(1-p^{\sigma-1})^{-1}\le
\ee^{-u}\ee^{4.6}\prod_{p\le z}(1-1/p)^{-1}$, and the last product is at most $2\log z$ for large $z$ by
Mertens' formula.
\end{proof}

\begin{lemma}[a large-deviation bound, by Chernoff's method]\label{lem:chernoff}
Let $Y\ge5$, and let $R$ be a random subset of the primes in $[5,Y]$ that contains each $\ell$
independently with probability $1/\ell$. There is an absolute $w_1$ such that for $w_1\le w\le Y$ and
$0<\delta<1$,
\[
\mathbb{P}\bigl(V_R<(1-\delta)V_{[5,w]}\bigr)\le\ee^{1-\delta w}.
\]
\end{lemma}

\begin{proof}
Put $g_\ell=-\log(1-2/(\ell-1))>0$, so that $V_R=\exp(-\sum_{\ell\in R}g_\ell)$. By Markov's inequality
applied to $V_R^{-w}$, with $c_\delta=(1-\delta)V_{[5,w]}$,
\[
\mathbb{P}(V_R<c_\delta)\le c_\delta^w\,\mathbb{E}\bigl[V_R^{-w}\bigr]=c_\delta^w\prod_{5\le\ell\le Y}\Bigl(1+\frac{\ee^{wg_\ell}-1}\ell\Bigr).
\]
For $\ell\le w$ the factor is at most $\ee^{wg_\ell}$, and these factors multiply to $V_{[5,w]}^{-w}$. For
$\ell>w$ we have $\ell\ge9$ (taking $w_1\ge9$), so $g_\ell\le2/(\ell-3)\le3/\ell$ and $wg_\ell\le3$; by
convexity $\ee^{wg_\ell}-1\le\frac{\ee^3-1}3\,wg_\ell\le20w/\ell$. Since $\pi(t)<3t/\log t$, partial summation
gives $\sum_{p>w}p^{-2}\le\int_w^\infty2\pi(t)t^{-3}\,\mathrm{d}t\le6/(w\log w)$, so the factors with
$\ell>w$ multiply to at most $\exp(120/\log w)\le\ee$ once $\log w\ge120$. Hence
$\mathbb{P}(V_R<c_\delta)\le(1-\delta)^w\,\ee\le\ee^{1-\delta w}$.
\end{proof}

\subsection{A sieve for shifted primes}

For $t\ge3$ and a set $R$ of primes $\ell\ge5$ put
\[
S_R(t)=\#\{p\le t:\ p\equiv3\ (\mathrm{mod}\ 4),\ \ell\nmid p^2-1\text{ for every }\ell\in R\}.
\]

\begin{lemma}\label{lem:shifted}
There are absolute constants $t_1$ and $C$ such that for $t\ge t_1$, every $z$ with $5<z\le\frac12\li t$
and every set $R\subseteq[5,z)$, with $u=\log(\frac12\li t)/\log z$,
\begin{multline*}
\Bigl|S_R(t)-\tfrac12\li(t)V_R\Bigr|\\
\le C\cdot\tfrac12\li(t)V_R\Bigl(\exp\bigl\{-\tfrac u2\bigl(\log u-\log\log3u-\log4-2\bigr)\bigr\}
+\frac1{\log t}\Bigr).
\end{multline*}
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:fl} in the setting of \cite[Example~6, pp.~22--24]{HR} with the polynomial
$F(m)=m^2-1$, modulus $k=4$, class $l=3$ and the sifting set $\fP=R$:
\[
\cA=\cA_t=\bigl(p^2-1\bigr)_{p\le t,\ p\equiv3\,(4)},\qquad X=\tfrac12\li t .
\]
Then $S(\cA_t;R,z)=S_R(t)$, since $P(z)=\prod_{\ell\in R}\ell$. In Example~6 one takes $X=\li t/\varphi(k)$
\cite[(3.48)]{HR} and, for primes $\ell\nmid k$, $\omega_0(\ell)=\rho_1(\ell)\ell/(\ell-1)$
\cite[(3.51)]{HR}, where $\rho_1(\ell)$ is the number of residues $m$ modulo $\ell$ with $F(m)\equiv0$ and
$\ell\nmid m$; for $\ell\ge5$ these are $m\equiv\pm1$, so $\rho_1(\ell)=\rho(\ell)=2$, and by \cite[(4.12)]{HR}
\[
\omega(\ell)=\frac{2\ell}{\ell-1}\quad(\ell\in R),\qquad\omega(p)=0\quad(p\notin R).
\]
For squarefree $d$ composed of primes of $R$, \cite[(3.52)]{HR} gives $|R_d|\le\rho(d)\{E(t,4d)+1\}=
2^{\nu(d)}\{E(t,4d)+1\}$. We verify the four conditions of Lemma~\ref{lem:fl}, with $\kappa=2$ and
$\alpha=\frac12$; each sum below over primes of $R$, or over $d$ composed of primes of $R$, is at most the
corresponding sum over all primes $\ell\ge5$, or over all squarefree $d$ prime to $6$, which is what we
bound.

$(\Omega_1)$: $\omega(\ell)/\ell=2/(\ell-1)\le\frac12$ for $\ell\ge5$; take $A_1=2$.

$(\Omega_2(2))$: for $2\le w\le z$, by \cite[(3.2), p.~52]{HR},
\begin{align*}
\sum_{\substack{w\le\ell<z\\ \ell\ge5}}\frac{2\log\ell}{\ell-1}&=2\sum_{\substack{w\le\ell<z\\
\ell\ge5}}\frac{\log\ell}\ell+2\sum_{\substack{w\le\ell<z\\ \ell\ge5}}\frac{\log\ell}{\ell(\ell-1)}\\
&\le2\log\frac zw+2+2\sum_{\ell\ge5}\frac{\log\ell}{\ell(\ell-1)}\le2\log\frac zw+3,
\end{align*}
since $\sum_{\ell\ge5}\log\ell/(\ell(\ell-1))=0.2257\ldots<\frac14$ (Section~\ref{sec:census}); take
$A_2=3$.

$(R_0)$: let $d$ be squarefree with $(d,6)=1$. Since $\pi(y;q,l)\le y/q+1$, we have $E(t,4d)\le
t/(4d)+1+\li t/\varphi(4d)$, and $\li t/\varphi(4d)=X/\varphi(d)\le(5/4)^{\nu(d)}X/d$. We have $\li t\ge
t/\log t$ for $t\ge10$ (the difference is increasing in $t$, and positive at $t=10$), so for $t\ge t_1$
we have $X\ge t/(2\log t)$, $\log X\ge\frac12\log t$, $X\log X\ge t/4$ and $X\ge\ee$. Hence
\[
|R_d|\le2^{\nu(d)}\Bigl(\frac{X\log X}d+2+\Bigl(\frac54\Bigr)^{\nu(d)}\frac Xd\Bigr)\le2\Bigl(\frac{X\log
X}d+1\Bigr)\Bigl(\frac52\Bigr)^{\nu(d)},
\]
which is $(R_0)$ with $L=2$ and $A_0'=5/2$.

$(R_1(2,\frac12))$: let $U\ge1$. Apply Lemma~\ref{lem:bv} with $x=t$, $h=2$, $k=4$, $A=2$ (so $k\le\log^2t$
for $t\ge t_1$) and $U_1=U+3$, and let $C_1$ be the resulting constant; put $C_0=C_1+3$. Since $X\le t$ and
$\log X\ge\frac12\log t$, we have $X^{1/2}\log^{-C_0}X\le2^{C_0}t^{1/2}\log^{-C_0}t\le t^{1/2}/(4\log^{C_1}t)$
as soon as $\log^3t\ge2^{C_0+2}$. For such $t$,
\begin{align*}
\sum_{\substack{d<X^{1/2}\log^{-C_0}X\\ (d,6)=1}}\mu^2(d)|R_d|&\le\sum_{d<t^{1/2}/(4\log^{C_1}t)}\mu^2(d)
2^{\nu(d)}E(t,4d)+\sum_{d<t^{1/2}}2^{\nu(d)}\\
&\ll_U\frac t{\log^{U+3}t}+t^{1/2}\log t\ll\frac X{\log^{U+2}X},
\end{align*}
using $\sum_{d\le y}2^{\nu(d)}\le\sum_{d\le y}\tau(d)\le y(1+\log y)$, where $\tau(d)$ is the number of
divisors of $d$, and $t/\log t\le2X$. For the bounded range of $t$ below this threshold the left side is
bounded, and $X/\log^{U+2}X$ is bounded below there, so the bound holds for all $t\ge t_1$ with a constant
depending on $U$.

Lemma~\ref{lem:fl} with $U=1$, $L=2$, $\kappa=2$, $\alpha=\frac12$, $\log(\kappa/\alpha)=\log4$ and
$W(z)=V_R$ now gives the statement, since $\log^{-1}X\le2/\log t$; the constants in $(R_1(2,\frac12))$
depend only on $U$, and none of the constants depends on $R$, so $t_1$ and $C$ are absolute.
\end{proof}

\section{The lower bound}\label{sec:lower}

\subsection{The family}

Let $w\ge5$, let $Q_w=[5,w]$ (a set of primes), $P_w=\prod_{\ell\in Q_w}\ell$ and $M=24P_w$. Let $q$ be the
least prime with $q\equiv21\pmod{40}$ and $q>w$, and $p_1$ the least prime with $p_1\equiv19\pmod{20}$ and
$p_1>w$. By Lemma~\ref{lem:sw} with the moduli $40$ and $20$, and since $\mathrm{Li}(2w)-\mathrm{Li}(w)\ge
w/\log(2w)$, both lie in $(w,2w]$ once $w\ge w_0$, an absolute constant; we assume $w\ge w_0$ from now on.
Let
\begin{itemize}
\item $\cP_w$ be the set of primes $p\nmid M$, $p\ne q$, with $p\equiv1\pmod4$ or $p\equiv\pm1\pmod\ell$ for
some $\ell\in Q_w$, and
\item $\mathfrak{B}_w$ the set of primes $p\nmid M$ with $p\equiv3\pmod4$ and $\ell\nmid p^2-1$ for every
$\ell\in Q_w$.
\end{itemize}
Every prime lies in $\cP_w$ or in $\mathfrak{B}_w$, or divides $M$, or equals $q$. Note that $p_1\in\cP_w$,
as $p_1\equiv-1\pmod5$, and that $p_1\equiv3\pmod4$. Let $a$ be the residue class modulo $M$ with
$a\equiv13\pmod{24}$ and $a\equiv-1\pmod\ell$ for every $\ell\in Q_w$.

\begin{lemma}\label{lem:family}
Let $m\in\langle\cP_w\rangle$ with $m\equiv1\pmod4$, and let $P$ be a prime with $P>M$ and $P\equiv
a(qm)^{-1}\pmod M$. Then $n=qmP$ is composite, $n\equiv1\pmod{12}$, and $\Lm(n)\ne0$.
\end{lemma}

\begin{proof}
Since $qm$ is prime to $M$, the class $a(qm)^{-1}$ is defined, and $n\equiv a\pmod M$. So
$n\equiv13\pmod{24}$, which gives $n\equiv1\pmod{12}$ and $n\equiv5\pmod8$, so $s=v_2(n-1)=2$; and $\ell\mid
n+1$ for every $\ell\in Q_w$. Next, $P\in\cP_w$: $P\nmid M$ and $P\ne q$ because $P>M>2w\ge q$ (for $w\ge w_0$ there are at least two primes in $(w/2,w]$, by
Lemma~\ref{lem:sw} with modulus $1$, so $P_w>w^2/4\ge w$ and $M=24P_w>2w$), and
$P\equiv13(qm)^{-1}\equiv1\pmod4$ because $q\equiv m\equiv1\pmod4$. We check Theorem~\ref{thm:crit}. Let
$p\mid mP$, so $p\in\cP_w$. If $p\equiv1\pmod4$, then $v_2(p-1)\ge2=s$, and Lemma~\ref{lem:local} gives
$u_p>0$ (if $v_2(p-1)>2$) or $v_p>0$ (if $v_2(p-1)=2$). Otherwise $p\equiv\epsilon\pmod\ell$ for some
$\ell\in Q_w$ and $\epsilon\in\{\pm1\}$, and the odd prime $\ell$ divides $\gcd(n+1,p-\epsilon)$, so $u_p>0$
if $\epsilon=1$ and $v_p>0$ if $\epsilon=-1$. At $p=q$: $q\equiv5\pmod8$ gives $v_2(q-1)=2=s$, hence
$v_q>0$, and $5$ divides both $q-1$ and $n+1$, hence $u_q>0$. Since $q\notin\cP_w$ and $q\ne P$, $q$ divides
$n$ exactly once, so $q\in O$ is a free prime. So (a) and (b) hold and $\Lm(n)\ne0$; and $n$ is composite.
\end{proof}

\begin{lemma}\label{lem:bad}
There are absolute constants $C'$ and $w_0'$, and numbers $\eta_w\to0$ as $w\to\infty$, such that for
$w\ge w_0'$ and $v\ge t_w:=\exp((\log w)^3)$,
\[
\sum_{\substack{p\in\mathfrak{B}_w\\ p\le v}}\frac1p\le\tfrac12V_{Q_w}(1+\eta_w)\log\log v+3\log\log w+C'.
\]
\end{lemma}

\begin{proof}
For $t\ge t_w$ (and $w$ large, so that $t_w\ge t_1$) the primes $p\le t$ of $\mathfrak{B}_w$ are among those
counted by $S_{Q_w}(t)$. Apply Lemma~\ref{lem:shifted} with $R=Q_w$ and $z=w+1$. Since $\log(\frac12\li
t)\ge\frac12\log t$ for $t\ge t_1$, its $u$ satisfies $u\ge(\log w)^3/(2\log(w+1))\ge(\log w)^2/3$, and for
$w$ large the bracket $\log u-\log\log3u-\log4-2$ is at least $1$. So
$S_{Q_w}(t)\le\frac12\li(t)V_{Q_w}(1+\eta'_w)$ with $\eta'_w=C(\ee^{-(\log w)^2/6}+(\log w)^{-3})$. Also
$\li t-t/\log t=\int_2^t\mathrm{d}u/\log^2u-2/\log2\le\sqrt t/\log^22+4t/\log^2t$, so $\li t\le(t/\log
t)(1+5/\log t)$ for $t\ge t_1$. By partial summation,
\[
\sum_{\substack{p\in\mathfrak{B}_w\\ t_w<p\le v}}\frac1p\le1+\int_{t_w}^v\frac{S_{Q_w}(t)}{t^2}\,\mathrm{d}t
\le1+\tfrac12V_{Q_w}(1+\eta'_w)\Bigl(1+\frac5{(\log w)^3}\Bigr)\log\log v,
\]
and the primes $p\le t_w$ contribute at most $\log\log t_w+O(1)=3\log\log w+O(1)$ by Mertens' formula. Take
$1+\eta_w=(1+\eta'_w)(1+5(\log w)^{-3})$.
\end{proof}

\subsection{The count}

\begin{proposition}\label{prop:lower}
There are absolute constants $w_2$, $x_0$ and $C''$ such that for $x\ge x_0$ and every $w$ with
$w_2\le w\le\cL$ and $\log P_w\le\cL/2$,
\[
\log\frac x{V_1(x)}\le\tfrac12V_{Q_w}(1+\eta_w)\,\cL+\log P_w+C''\log w,
\]
where $\eta_w$ is as in Lemma~\ref{lem:bad}.
\end{proposition}

For large $w$ the condition $w\le\cL$ follows from $\log P_w\le\cL/2$, since $\log P_w\ge w/2$ for large $w$
by the prime number theorem (Lemma~\ref{lem:sw} with modulus $1$); we keep it for convenience.

\begin{proof}
Let $w_2\ge\max(w_0,w_0')$. By Lemma~\ref{lem:family}, $V_1(x)$ is at least the number of pairs $(m,P)$
with $m\in\langle\cP_w\rangle$, $m\equiv1\pmod4$, $m\le x^{1/3}$, and $P$ a prime in $(x^{1/2},x/(qm)]$ with
$P\equiv a(qm)^{-1}\pmod M$; indeed $P>x^{1/2}>M$ (as $M\le24\ee^{\cL/2}=24(\log x)^{1/2}$), and $qm\le
2\cL x^{1/3}<x^{1/2}$, so $P$ is the only prime factor of $n=qmP\le x$ above $x^{1/2}$ and distinct pairs give
distinct $n$.

\emph{The primes $P$.} Fix $m$ and put $Y=x/(qm)\ge x^{0.6}$. By Lemma~\ref{lem:sw} with the modulus $M$ in
place of $q$ and with $A=3$,
\[
\pi(Y;M,c)-\pi(x^{1/2};M,c)\ge\frac{\mathrm{Li}(Y)-\mathrm{Li}(x^{1/2})}{\varphi(M)}-O\Bigl(\frac Y{(\log
x)^3}\Bigr)
\]
for every class $c$ prime to $M$, with an absolute implied constant. Here $\mathrm{Li}(Y)-\mathrm{Li}(x^{1/2})
\ge(Y-x^{1/2})/\log Y$ and $\varphi(M)\le M\le\log x$, so for $x\ge x_0$ the number of admissible $P$ is at
least $Y/(2\varphi(M)\log x)$. Hence
\[
V_1(x)\ge\frac x{2q\varphi(M)\log x}\,S_1,\qquad S_1=\sum_{\substack{m\in\langle\cP_w\rangle,\ m\le x^{1/3}\\
m\equiv1\ (\mathrm{mod}\ 4)}}\frac1m .
\]

\emph{The sum $S_1$.} Write $S(y)=\sum_{m\in\langle\cP_w\rangle,\,m\le y}1/m$. The elements of
$\langle\cP_w\rangle$ are odd. Since $p_1\in\cP_w$ and $p_1\equiv3\pmod4$, the map $m\mapsto p_1m$ sends the
$m\in\langle\cP_w\rangle$ with $m\equiv3\pmod4$ and $m\le x^{1/3}/p_1$ injectively to elements $\equiv1\pmod4$
that are at most $x^{1/3}$; so these $m$ contribute at most $p_1S_1$ to $S(x^{1/3}/p_1)$, and
$S(x^{1/3}/p_1)\le(1+p_1)S_1$. By Lemma~\ref{lem:rankin-low} with $y=x^{1/3}/p_1$ and $v=y^{1/6}$,
\[
S(x^{1/3}/p_1)\ge\frac12\prod_{\substack{p\in\cP_w\\ p\le v}}\Bigl(1-\frac1p\Bigr)^{-1}\ge
\frac12\exp\Bigl(\sum_{\substack{p\in\cP_w\\ p\le v}}\frac1p\Bigr).
\]
Here $\log v\in[\frac1{19}\log x,\frac1{18}\log x]$, so $\log\log v=\cL+O(1)$, and $v\ge t_w$ because
$(\log w)^3\le(\log\cL)^3$. Every prime $p\le v$ lies in $\cP_w$ or $\mathfrak{B}_w$, divides $M$ (so $p\le
w$), or equals $q$. By Mertens' formula and Lemma~\ref{lem:bad},
\begin{align*}
\sum_{\substack{p\in\cP_w\\ p\le v}}\frac1p&\ge\sum_{p\le v}\frac1p-\sum_{\substack{p\in\mathfrak{B}_w\\
p\le v}}\frac1p-\sum_{p\le w}\frac1p-\frac1q\\
&\ge\bigl(1-\tfrac12V_{Q_w}(1+\eta_w)\bigr)\cL-4\log\log w-O(1),
\end{align*}
since $\log\log v\le\cL$ in the second sum and $\log\log v\ge\cL-O(1)$ in the first.

\emph{Collecting.} We have $\log q\le\log(2w)$, $\log(1+p_1)\le\log(2w+1)$, $\log\varphi(M)\le\log24+\log
P_w$ and $\log\log x=\cL$. Therefore
\begin{multline*}
\log V_1(x)\ge\log x-\cL-\log P_w-2\log(2w+1)\\+\bigl(1-\tfrac12V_{Q_w}(1+\eta_w)\bigr)\cL-4\log\log w-O(1),
\end{multline*}
which is the statement.
\end{proof}

\begin{corollary}\label{cor:lower}
As $x\to\infty$, $\log(x/V_1(x))\le(\kappa_0/2+o(1))\cL/(\log\cL)^2$.
\end{corollary}

\begin{proof}
Take $w=\cL/(\log\cL)^3$. For large $x$ we have $w\ge w_2$, $w\le\cL$, and $\log P_w<3w\le\cL/2$ by
\eqref{eq:cheb}. Since $Q_w=[5,\lfloor w\rfloor+1)$, Lemma~\ref{lem:kappa} gives
$V_{Q_w}=(\kappa_0+o(1))/(\log w)^2$, and $\log w=\log\cL-3\log\log\cL=(1+o(1))\log\cL$; also
$\eta_w\to0$. So Proposition~\ref{prop:lower} gives $\log(x/V_1(x))\le(\kappa_0/2+o(1))\cL/(\log\cL)^2+
3\cL/(\log\cL)^3+O(\log\cL)$.
\end{proof}

\section{The upper bound}\label{sec:upper}

Let $x$ be large and put
\begin{gather*}
\cL=\log\log x,\qquad y_1=\cL^2,\qquad t_0=\exp\bigl((\log\cL)^3\bigr),\\
T_1=x^{1/\cL^3},\qquad P_{y_1}=\prod_{\ell\in[5,y_1]}\ell,
\end{gather*}
so that $\log P_{y_1}<3\cL^2$ by \eqref{eq:cheb}. For $n\equiv1\pmod{12}$ let $R_0(n)$ be the set of primes
$\ell\in[5,y_1]$ that divide $n+1$; as $3\nmid n+1$, these are all the odd primes $\ell\le y_1$ dividing
$n+1$. For a set $R\subseteq[5,y_1]$ put
\begin{gather*}
\cS'(R)=\{p:\ t_0<p\le T_1,\ p\equiv3\ (\mathrm{mod}\ 4),\ \ell\nmid p^2-1\text{ for every }\ell\in R\},\\
\Pi(R)=\prod_{p\in\cS'(R)}\Bigl(1-\frac1p\Bigr).
\end{gather*}

\begin{lemma}[key step]\label{lem:key}
Let $n\equiv1\pmod{12}$ be composite with $\Lm(n)\ne0$, and let $p\in\cS'(R_0(n))$ divide $n$. Then some
prime $\ell>y_1$ divides both $n+1$ and $p^2-1$.
\end{lemma}

\begin{proof}
Here $s=v_2(n-1)\ge2>1=v_2(p-1)$. By Theorem~\ref{thm:crit}(a), $u_p+v_p>0$, and by Lemma~\ref{lem:local}
some odd prime $\ell$ divides $n+1$ and $p-1$ or $p+1$. Since $3\nmid n+1$, $\ell\ne3$; and $\ell\notin
R_0(n)$ by the definition of $\cS'$, so $\ell\notin[5,y_1]$. Hence $\ell>y_1$.
\end{proof}

\emph{The decomposition.} Let $n$ be counted by $V_1(x)$ and write $R=R_0(n)$. Let $n_1$ be the product of
the prime powers $p^e\,\|\,n$ with $p\in\cS'(R)$, and $n_2=n/n_1$. For each prime $p\mid n_1$ let $\ell_p$ be
the least prime $\ell>y_1$ with $\ell\mid n+1$ and $\ell\mid p^2-1$ (Lemma~\ref{lem:key}), and let
$\Lambda=\{\ell_p:p\mid n_1\}$. Then $\prod_{\ell\in\Lambda}\ell$ divides $n+1$, every $\ell\in\Lambda$
satisfies $y_1<\ell\le(T_1+1)/2$, and every prime factor of $n_1$ lies in $(t_0,T_1]$ and is $\equiv\pm1$
modulo some element of $\Lambda$. We call $(R,n_1,\Lambda)$ the \emph{type} of $n$.

\emph{Step 1: exceptional $n$.} Suppose $n_1>x^{1/4}$ or $\prod_{\ell\in\Lambda}\ell>x^{1/4}$. Then $n$, or
$n+1$, has a divisor $d>x^{1/4}$ with $P^+(d)\le T_1$. The number of $n\le x$ with such a divisor of $n$ or
of $n+1$ is at most $\sum_{d>x^{1/4},\,P^+(d)\le T_1}2(x+1)/d$, and by Lemma~\ref{lem:rankin-up} with
$z=T_1$, $Y=x^{1/4}$ and $u=\cL^3/4$ this is at most $800\,x\,\ee^{-\cL^3/4}\log x\le x\ee^{-\cL^3/5}$ for
large $x$.

\emph{Step 2: a sieve for each type.} Fix a type $(R,n_1,\Lambda)$ with $n_1\le x^{1/4}$ and
$\prod_{\ell\in\Lambda}\ell\le x^{1/4}$, and put $q'=12P_{y_1}\prod_{\ell\in\Lambda}\ell$ and
$\fP=\cS'(R)\setminus\Lambda$. Every $n$ of this type satisfies: $n=n_1n_2$ with $n_2\le x/n_1$ free of prime
factors in $\fP$; $n\equiv1\pmod{12}$; for $\ell\in[5,y_1]$, $\ell\mid n+1$ exactly when $\ell\in R$; and
$n\equiv-1\pmod\ell$ for $\ell\in\Lambda$. The last three conditions allow exactly
\[
\prod_{\ell\in[5,y_1]\setminus R}(\ell-1)=\varrho(R)P_{y_1},\qquad\varrho(R)=\prod_{\ell\in R}\frac1\ell
\prod_{\ell\in[5,y_1]\setminus R}\Bigl(1-\frac1\ell\Bigr),
\]
classes of $n$ modulo $q'$. The integer $n_1$ is prime to $q'$, since its prime factors exceed $t_0>y_1$
and divide $n$, while the elements of $\Lambda$ divide $n+1$; so for each allowed class $c$ the integer
$n_2$ lies in the single class $cn_1^{-1}$ modulo $q'$. The primes of $\fP$ exceed $y_1$ and are not in
$\Lambda$, so they do not divide $q'$. For one class we apply Lemma~\ref{lem:brun} to
$\cA=(n_2:\ 1\le n_2\le x/n_1,\ n_2\equiv cn_1^{-1}\ (\mathrm{mod}\ q'))$ with the sifting set $\fP$,
$X=x/(n_1q')$ and $\omega(p)=1$ for $p\in\fP$: for squarefree $d$ composed of primes of $\fP$,
$|\cA_d|=X/d+\vartheta$ with $|\vartheta|\le1$ \cite[Example~2, (3.6), p.~16]{HR}, which is (R);
$(\Omega_1)$ holds with $A_1=2$ and $(\Omega_2(1))$ with $A_2=1$ by \cite[(3.2)]{HR}; and $z=T_1+1\le X$,
since $q'\le12\ee^{3\cL^2}x^{1/4}$ gives $X\ge x^{1/2-o(1)}$. So the class contributes at most $B_5X
\prod_{p\in\fP}(1-1/p)$, with $B_5$ absolute. Removing the primes of $\Lambda$ from the product costs at
most a factor $2$ each. Summing over the classes, the number of $n$ of the type $(R,n_1,\Lambda)$ is at most
\begin{equation}\label{eq:type}
\frac{B_5}{12}\cdot\frac{x\,\varrho(R)\,2^{|\Lambda|}\,\Pi(R)}{n_1\prod_{\ell\in\Lambda}\ell}.
\end{equation}

\emph{Step 3: the sum over $n_1$ and $\Lambda$.} For a prime $\ell$ put $s_\ell=\sum_{p\le T_1,\,
p\equiv\pm1\,(\ell)}1/p$, and for a set $\Lambda$ let $\mathcal{T}_\Lambda$ be the set of primes in
$(t_0,T_1]$ that are $\equiv\pm1$ modulo some $\ell\in\Lambda$. Let $(n_1,\Lambda)$ arise from some counted
$n$. For each $\ell\in\Lambda$ choose $p_\ell\mid n_1$ with $\ell_{p_\ell}=\ell$; the $p_\ell$ are distinct,
$p_\ell\le T_1$, $p_\ell\equiv\pm1\pmod\ell$, and $n_1=\bigl(\prod_{\ell\in\Lambda}p_\ell\bigr)n''$ with
$n''\in\langle\mathcal{T}_\Lambda\rangle$, since every prime factor of $n_1$ lies in $\mathcal{T}_\Lambda$.
So, for fixed $\Lambda$, every $n_1$ that arises is a product of this form (the choice of the $p_\ell$ may
depend on $n$, but each such $n_1$ has at least one such representation and so is counted at least once on
the right), and
\[
\sum_{n_1}\frac1{n_1}\le\prod_{\ell\in\Lambda}s_\ell\cdot\prod_{p\in\mathcal{T}_\Lambda}\Bigl(1-\frac1p
\Bigr)^{-1}\le\prod_{\ell\in\Lambda}s_\ell\cdot\ee^{1/t_0}\exp\Bigl(\sum_{\ell\in\Lambda}s_\ell\Bigr),
\]
using $(1-1/p)^{-1}\le\exp(1/p+1/p^2)$ and $\sum_{p>t_0}p^{-2}\le1/t_0$. Summing over all sets $\Lambda$ of
primes in $(y_1,T_1]$,
\begin{equation}\label{eq:step3}
\sum_{(n_1,\Lambda)}\frac{2^{|\Lambda|}}{n_1\prod_{\ell\in\Lambda}\ell}\le\ee^{1/t_0}\prod_{y_1<\ell\le T_1}
\Bigl(1+\frac{2s_\ell\ee^{s_\ell}}\ell\Bigr).
\end{equation}
By Lemma~\ref{lem:bt-sum}, $s_\ell\le12(2+\log\ell+\cL)/(\ell-1)$, which is at most $1$ for $\ell>\cL^2$ and
large $x$ (it decreases in $\ell$). So the logarithm of the product in \eqref{eq:step3} is at most
$24\ee\sum_{m>\cL^2}(2+\log m+\cL)/(m(m-1))$, and the estimates $\sum_{m\ge M'}1/(m(m-1))=1/(M'-1)$ and
$\sum_{m\ge M'}\log m/(m(m-1))\le2(\log(M'-1)+1)/(M'-1)$ (for $M'\ge3$) show that it is $O(1/\cL)$. Hence the
left side of \eqref{eq:step3} is at most $\ee^{1/t_0+O(1/\cL)}\le\ee$ for large $x$. Each $\ell\in\Lambda$ is
paid for twice, by $1/\ell$ (as $\ell\mid n+1$) and by $s_\ell$ (as $p_\ell\equiv\pm1\pmod\ell$); this is why
the rescues by large primes cost so little.

\emph{Step 4: the sifting density.} Let $R\subseteq[5,y_1]$. For $t_0\le t\le T_1$ apply
Lemma~\ref{lem:shifted} with this $R$ and $z=y_1+1$ (for large $x$, $t_0\ge t_1$ and $z\le\frac12\li t_0$).
Its $u$ satisfies $u\ge(\log t_0)/(2\log(\cL^2+1))\ge(\log\cL)^2/5$, so for large $x$
\[
S_R(t)\ge\tfrac12\li(t)V_R(1-\eta),\qquad\eta=C\bigl(\ee^{-(\log\cL)^2/10}+(\log\cL)^{-3}\bigr)\to0,
\]
uniformly in $R$. By partial summation over $(t_0,T_1]$, using $S_R(T_1)/T_1\ge0$, $S_R(t_0)/t_0\le1$ and
$\li t\ge t/\log t$,
\[
\sum_{p\in\cS'(R)}\frac1p\ge-1+\tfrac12V_R(1-\eta)\bigl(\log\log T_1-\log\log t_0\bigr)
=-1+\tfrac12V_R(1-\eta)\cL'',
\]
where $\cL''=\cL-3\log\cL-3\log\log\cL$. Hence $\Pi(R)\le\exp(-\sum_{p\in\cS'(R)}1/p)\le\ee\cdot
\exp(-\frac12V_R(1-\eta)\cL'')$.

\emph{Step 5: the sum over $R$.} By Steps 1--4,
\[
V_1(x)\le x\ee^{-\cL^3/5}+\frac{B_5\ee^2}{12}\,x\sum_{R\subseteq[5,y_1]}\varrho(R)\exp\bigl(-\tfrac12V_R(1-\eta)
\cL''\bigr).
\]
The numbers $\varrho(R)$ are the probabilities of the random set $R$ of Lemma~\ref{lem:chernoff} with $Y=y_1$.
Let $\delta\in(0,1)$, and split the sum according to whether $V_R\ge(1-\delta)V_{[5,\cL]}$. The first part
is at most $\exp(-\frac12(1-\delta)(1-\eta)V_{[5,\cL]}\cL'')$, and by Lemma~\ref{lem:chernoff} with $w=\cL$
the second is at most $\ee^{1-\delta\cL}$. By Lemma~\ref{lem:kappa}, $V_{[5,\cL]}=(\kappa_0+o(1))/(\log
\cL)^2$, and $\cL''=(1+o(1))\cL$; the terms $x\ee^{-\cL^3/5}$ and $x\ee^{1-\delta\cL}$ are of smaller order.
So for every $\delta>0$ and $x\ge x_0(\delta)$,
\[
V_1(x)\le x\exp\Bigl(-(1-2\delta)\frac{\kappa_0}2\cdot\frac{\cL}{(\log\cL)^2}\Bigr).
\]
With Corollary~\ref{cor:lower}, this proves Theorem~\ref{thm:main}(ii). \qed

\begin{remark}
The upper bound uses only clause (a) of Theorem~\ref{thm:crit}, and it ignores the primes $p\equiv1\pmod4$
with $v_2(p-1)<s$, which can fail (a) when $s\ge3$; dropping conditions keeps an upper bound. The lower
bound shows that nothing is lost: its integers have $s=2$, where such primes do not occur.
\end{remark}

\section{Remarks and questions}\label{sec:remarks}

\begin{remark}[a finer form; sketch]\label{rem:finer}
Put
\[
F(\cL)=\min_w\Bigl(\tfrac12V_{[5,w]}\cL+\log P_w\Bigr),
\]
the minimum being over $w=4$ (that is, $[5,w]=\emptyset$, $V_\emptyset=1$, $P_w=1$) and the primes $w\ge5$.
Proposition~\ref{prop:lower} at a minimising $w$ should give $\log(x/V_1(x))\le F(\cL)+O(\cL/(\log\cL)^5)$.
In the other direction, a sharper large-deviation bound, $\mathbb{P}(V_R\le V_{[5,w]})\le\exp(-\log
P_w+O(w/(\log w)^2))$ (Markov's inequality at the exponent $\frac12w\log w$ in place of $w$), together with a
decomposition of the sum over $R$ in Step~5 according to the largest $w$ with $V_R\le V_{[5,w]}$, should give
$\log(x/V_1(x))\ge F(\cL)-O(\cL/(\log\cL)^4)$. We have checked these steps only in outline, so the finer
form $\log(x/V_1(x))=F(\cL)+O(\cL/(\log\cL)^4)$ is not claimed as proved. A short computation, which we omit, gives
$F(\cL)=(\kappa_0/2)(\cL/(\log\cL)^2)(1+(6+o(1))\log\log\cL/\log\cL)$, which converges to its first term
very slowly (Section~\ref{ss:size}).
\end{remark}

\begin{remark}[residue classes; sketch]\label{rem:classes}
For fixed $q$ and $a$, the same arguments should give $\log(x/V_1(x;q,a))\sim(\kappa_{q,a}/2)\cL/(\log
\cL)^2$, where $V_1(x;q,a)$ counts the $n$ of $V_1(x)$ with $n\equiv a\pmod q$, unless this count is $0$ for
all large $x$ (for example when $7\mid\gcd(a,q)$). Here
$\kappa_{q,a}=\kappa_0\cdot2(1-2^{1-s_{q,a}})\prod_{\ell\in \mathcal{F}_{q,a}}(\ell-1)/(\ell-3)$, where $\mathcal{F}_{q,a}$ is the
set of primes $\ell\ge5$ with $\ell\mid q$ and $\ell\nmid a+1$ (such $\ell$ never divide $n+1$), and
$s_{q,a}$ is the least value of $v_2(n-1)$ for $n\equiv a\pmod q$ with $n\equiv1\pmod{12}$ (for $s\ge3$
the primes $p\equiv1\pmod4$ with $v_2(p-1)<s$ also fail, which the factor $2(1-2^{1-s})$ records). For
example $q=60$, $a=25$ forces $5\mid n$, so $5\nmid n+1$ and $\kappa_{60,25}=2\kappa_0$. The upper bound
adapts directly; for the lower bound the family must respect the class, which it can when the class allows
a free prime. We have not written this out.
\end{remark}

\begin{remark}[parity cancellations]\label{rem:parity2}
The integers, squares excluded, at which (a) holds and $\Lm(n)=0$ (Remark~\ref{rem:parity}) number
$0.0101\,V_1(x)$,
$0.0117\,V_1(x)$ and $0.0127\,V_1(x)$ at $x=10^9$, $10^{10}$ and $5\cdot10^{10}$ (Table~\ref{tab:census}). In
the configurations that dominate Theorem~\ref{thm:main}(ii) free primes are plentiful, and we expect these
integers to be $o(V_1(x))$; we have not proved this.
\end{remark}

\emph{A question.} For a fixed discriminant $\Delta\notin\{-3,-4\}$, how often does no monic quadratic of
discriminant $\Delta$ (or of discriminant in a fixed class) give a liar? The local counts are then counts of
points of a line in a subgroup of $\mathbb{F}_{p^2}^\times$, not the multiplicative quantities of
Theorem~\ref{thm:fs}, and the methods of this paper do not apply directly.

\section{Numerical work}\label{sec:census}

\subsection{Census}

Table~\ref{tab:census} counts, for each $x$, all odd composite $n\le x$ (primes excluded, as in
\cite{FS}). It was computed by three programs written independently of one another.
\begin{itemize}
\item A program that decides $\Lm(n)\ne0$ at every $n$ by Theorem~\ref{thm:crit}, from a segmented sieve,
and evaluates the formula of Theorem~\ref{thm:fs} exactly at every odd composite $n\le10^7$ and at every
odd composite $n\equiv1$ modulo $1009$ (in the run to $10^9$) or modulo $10007$ (in the run to
$5\cdot10^{10}$) above $10^7$; the
two agreed at all $4\,776\,170$ and all $6\,620\,927$ such $n$, and the run to $5\cdot10^{10}$ reproduced
every count of the run to $10^9$.
\item A second program, written without reading the first, that evaluates the formula of
Theorem~\ref{thm:fs} exactly at every odd composite $n\le10^{10}$, and also decides Theorem~\ref{thm:crit};
the two agreed at all $4\,544\,947\,489$ odd composites up to $10^{10}$.
\item A PARI/GP script \cite{PARI} that evaluates the formula of Theorem~\ref{thm:fs} at every odd
composite $n\le10^7$.
\end{itemize}
The rows up to $10^7$ are reproduced by all three programs, the rows $10^8$, $10^9$ and $10^{10}$ by the
first two, and the row $5\cdot10^{10}$ was computed by the first program only. For the rows above $10^7$ the
script checks only internal consistency: the number of odd composites against $\pi(x)$, and the identity of
Proposition~\ref{prop:density}.

\begin{table}[!htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}rrrcrrcr@{}}
\toprule
$x$ & odd comp. & $Z(x)$ & $Z(x)/x$ & comp.\ $\equiv1$ & $V_1(x)$ & ratio & parity (sq.)\\
\midrule
$10^3$ & 332 & 117 & 0.1170 & 47 & 13 & 0.277 & 0 (0)\\
$10^4$ & 3\,771 & 1\,202 & 0.1202 & 533 & 164 & 0.308 & 0 (0)\\
$10^5$ & 40\,408 & 12\,459 & 0.1246 & 5\,959 & 1\,833 & 0.308 & 5 (1)\\
$10^6$ & 421\,502 & 128\,143 & 0.1281 & 63\,769 & 18\,959 & 0.297 & 84 (5)\\
$10^7$ & 4\,335\,421 & 1\,309\,623 & 0.1310 & 667\,322 & 191\,032 & 0.286 & 1\,266 (34)\\
$10^8$ & 44\,238\,545 & 13\,326\,513 & 0.1333 & 6\,893\,312 & 1\,900\,132 & 0.276 & 16\,060 (130)\\
$10^9$ & 449\,152\,466 & 135\,185\,220 & 0.1352 & 70\,622\,467 & 18\,770\,580 & 0.266 & 190\,409 (444)\\
$10^{10}$ & 4\,544\,947\,489 & 1\,368\,053\,549 & 0.1368 & 719\,573\,907 & 184\,853\,691 & 0.257 & 2\,159\,766 (1\,514)\\
$5\cdot10^{10}$ & 22\,880\,345\,422 & 6\,889\,941\,831 & 0.1378 & 3\,636\,760\,470 & 913\,485\,305 & 0.251 & 11\,589\,224 (3\,492)\\
\bottomrule
\end{tabular}
\caption{Odd composites $n\le x$. ``Odd comp.'': the number of odd composites $n\le x$; ``comp.\
$\equiv1$'': composites $n\le x$ with $n\equiv1\pmod{12}$; ``ratio'': $V_1(x)$ divided by that number;
``parity (sq.)'': odd composites, squares excluded, at which condition (a) of Theorem~\ref{thm:crit}
holds and $\Lm(n)=0$, and in brackets the squares at which (a) holds. The number of odd composites with $\Lm(n)\ne0$ is the second column minus the third. Rows up to
$10^7$: three independent programs; rows $10^8$ to $10^{10}$: two; row $5\cdot10^{10}$: one.}\label{tab:census}
\end{table}

In every run, every odd composite in the classes $3,5,7,11$ modulo $12$ has $\Lm(n)\ne0$ and every one in the
class $9$ has $\Lm(n)=0$, as Theorem~\ref{thm:mod12} requires. The ratio $Z(x)/x$ increases slowly towards
$1/6=0.1667$, and the proportion of class-$1$ composites with $\Lm(n)\ne0$ decreases slowly, from $0.308$
at $10^4$ to $0.251$ at $5\cdot10^{10}$; by Theorem~\ref{thm:main}(ii) it tends to $0$, but more slowly than
any power of $\log x$. The census lies far below the range in which the leading term of
Theorem~\ref{thm:main}(ii) can be expected to describe $V_1(x)$ accurately (Section~\ref{ss:size}).

\subsection{How large $x$ must be}\label{ss:size}

The function $F(\cL)$ of Remark~\ref{rem:finer} is the main part of the bound of
Proposition~\ref{prop:lower}, minimised over $w$; by that remark it is expected to give $\log(x/V_1(x))$ up to
$O(\cL/(\log\cL)^4)$. Table~\ref{tab:F} compares it with the leading term $(\kappa_0/2)\cL/(\log\cL)^2$ of
Theorem~\ref{thm:main}(ii). The table is computed: the script of checks (Section~\ref{ss:checks})
evaluates $\frac12V_{[5,w]}\cL+\log P_w$ for the empty set and for every prime $w\le10^6$ and takes the
minimum, and two other programs, written independently of each other (by the exploration that found the
proofs of Sections~\ref{sec:lower} and~\ref{sec:upper}, with the primes up to $2\cdot10^7$, and by the
session that reviewed it), give the same values.

\begin{table}[!htbp]
\centering
\footnotesize
\begin{tabular}{@{}rrrrr@{}}
\toprule
$\cL=\log\log x$ & $\log_{10}\log_{10}x$ & $F(\cL)$ & minimising $w$ & $F(\cL)\big/\bigl(\tfrac{\kappa_0}2\cL/(\log\cL)^2\bigr)$\\
\midrule
$3$ & $0.94$ & $1.50$ & none & $0.67$\\
$10$ & $3.98$ & $4.11$ & $5$ & $2.42$\\
$10^2$ & $43.07$ & $19.29$ & $11$ & $4.54$\\
$10^4$ & $4\,342.58$ & $480.58$ & $139$ & $4.52$\\
$10^6$ & $434\,294.12$ & $16\,897.49$ & $3\,347$ & $3.58$\\
$10^8$ & $43\,429\,447.83$ & $777\,852.79$ & $114\,077$ & $2.93$\\
\bottomrule
\end{tabular}
\caption{The minimum $F(\cL)$ of $\frac12V_{[5,w]}\cL+\log P_w$ over $w$ (``none'': the empty set of
primes), and its ratio to the leading term of Theorem~\ref{thm:main}(ii), with $\kappa_0=1.80205$. Computed
values (Section~\ref{ss:checks}); the decimals are rounded.}\label{tab:F}
\end{table}

The ratio decreases towards $1$ only for very large $\cL$; it is still $2.93$ at $\log\log x=10^8$. The
minimising set of primes is empty as long as $\frac12\cL<\frac14\cL+\log5$, that is, for $\cL<4\log5$, or
$\log x<5^4=625$: so for $x<\ee^{625}\approx10^{271.4}$ the best configuration of Section~\ref{sec:lower}
puts no condition on $n+1$. The set $[5,7]$ overtakes $\{5\}$ at $\cL=12\log7=23.35$, and $[5,11]$ overtakes
$[5,7]$ at $\cL=30\log11=71.94$. As a control, if $V_{[5,w]}$ is replaced by the one-sided product
$\prod_{5\le\ell\le w}(1-1/(\ell-1))$, which decays like $1/\log w$ instead of $1/(\log w)^2$, the ratio grows
without bound ($23.14$ at $\cL=10^8$).

\subsection{The mechanism in the census range}\label{ss:mech}

The following data test the mechanism behind Theorem~\ref{thm:main}(ii), not the theorem itself. They are
quoted from the logs of two programs: the program of the exploration that found the proofs of
Sections~\ref{sec:lower} and~\ref{sec:upper}, and independent code of the session that reviewed it. The
second reproduced exactly every figure of the first that is quoted here for $x\le10^9$ (the slopes of the
last paragraph with the weights stated there), and it computed the range of rates given in that paragraph.
The script of checks does not recompute them.

\emph{Local failure rates.} For the pairs $(n,p)$ with $n\le10^9$ composite, $n\equiv1\pmod{12}$, $p\mid n$,
$p\ge100$ and cofactor $n/p^e\ge\max(p,1000)$, where $p^e\,\|\,n$, group the pairs by the model probability
\[
\bigl(1-2^{1-s}\bigr)\prod_{\substack{\ell\in Q(n)\\ \ell\le(p+1)/2}}\Bigl(1-\frac2{\ell-1}\Bigr),
\]
where $Q(n)$ is the set of odd primes dividing $n+1$, that $p$ fails condition (a) of Theorem~\ref{thm:crit}.
Fiori and Shallue \cite[Remark~19]{FS} make a naive estimate of the same kind: for a Carmichael number
$n\equiv1\pmod4$ and a prime $p\equiv3\pmod4$ dividing $n$, they estimate the probability that $v_p=0$ as
$\prod_{\ell\mid p+1}(\ell-2)/(\ell-1)$, the product being over the odd primes $\ell$. In each of nine bins of width $0.1$ from $0.1$ to $1$ (each with more than $10^6$ pairs) the observed
proportion of failures differs from the mean model probability by at most $0.021$ (the observed proportion
is the larger in every bin). With the primes of $n-1$
in place of those of $n+1$, the observed proportions stay between $0.46$ and $0.74$ while the model ranges
from $0.17$ to $0.95$.

\emph{Rescue by large primes.} Of the $18\,961\,433$ composite $n\le10^9$ with $n\equiv1\pmod{12}$ at which
(a) holds, the proportion that would fail (a) if only the primes $\ell\le y$ dividing $n+1$ were allowed is
$0.0227$, $0.0064$, $0.00135$ and $3.9\cdot10^{-5}$ for $y=13$, $31$, $101$ and $1009$. This is the effect
that Step~3 of Section~\ref{sec:upper} bounds.

\emph{Large deviations.} Group the composite $n\le10^9$ in the class $1$ modulo $12$ with $s=2$ by
$R=Q(n)\cap\{5,7,11,13\}$. The proportion with $\Lm(n)\ne0$ rises from $0.328$ for $R=\emptyset$ to $0.828$ for
$R=\{5,7,11,13\}$. A least-squares fit of the logarithm of this proportion against $\frac12V_R$ has a slope
that becomes steeper as $x$ grows from $10^6$ to $10^9$, under every weighting of the patterns that was tried;
with each pattern weighted by its number of $n$ with $\Lm(n)\ne0$ the slope goes from $-1.47$ to $-1.91$. The
rate of steepening depends on the weights (between $0.99$ and $1.92$ per unit of $\log\log x$), and we do
not read its size as a confirmation of the model.

\subsection{Checks}\label{ss:checks}

The script \tn{checks.gp} (PARI/GP 2.19.1) recomputes the following: Lemma~\ref{lem:local} against the
greatest common divisors at all $1\,125\,071$ pairs $(n,p)$ with $n\le10^6$; Theorem~\ref{thm:crit} against
Theorem~\ref{thm:fs} at all $421\,502$ odd composites $n\le10^6$; Definition~\ref{def:frob}, in the
equivalent form that it takes for Jacobi symbol $-1$ ($F_1=1$ and $F_2=f$; cf.\ \cite[Proposition~8]{FS}),
by testing all $n^2$ monic quadratics, against Theorem~\ref{thm:fs} at every odd composite $n\le135$, and
against the count $n(n-1)/2$ at every odd prime $n\le135$; the two liars of Theorem~\ref{thm:mod12}(i) and the liar $x^2-x+1$ of Remark~\ref{rem:roots}, by
the same test, at every composite $n\le3001$ in their classes; Fiori and Shallue's first family and the
density $1/18$ of Section~\ref{ss:credit}; the four numbers of Remark~\ref{rem:parity}; the rows of
Table~\ref{tab:census} up to $10^7$; the conclusion of Lemma~\ref{lem:family} for $w=5,7,11$ (where $q=61$),
in the more general form in which $P$ is not singled out, and Lemma~\ref{lem:key} in the form ``some prime
$\ell\ge5$ divides $\gcd(n+1,p^2-1)$'', up to $10^7$; the constants $\kappa_0$ and
$\sum_{\ell\ge5}\log\ell/(\ell(\ell-1))$, and $\pi(10^9;12,1)$ with the identity of
Proposition~\ref{prop:density} at $10^9$; the ratios of Remark~\ref{rem:parity2}; and Table~\ref{tab:F}
with the crossing points of Section~\ref{ss:size}. The rows of Table~\ref{tab:census} above $10^7$, the
counts of agreement between the programs ($4\,776\,170$, $6\,620\,927$ and $4\,544\,947\,489$) and the data of
Section~\ref{ss:mech} are taken from the logs of the programs that computed them and are not recomputed by
the script. The
script also runs controls that must fail, and each control fails: for example, the criterion without the
parity clause (b) disagrees with Theorem~\ref{thm:fs} at $89$ odd composites up to $10^6$, the family of
Lemma~\ref{lem:family} without the free prime $61$ contains $n$ with $\Lm(n)=0$, the key step with $n-1$ in
place of $n+1$ fails at $73\,581$ of the $81\,089$ pairs, and the ratio of Table~\ref{tab:F} computed with the
one-sided product does not decrease.

The script \tn{checks.gp}, its output \tn{checks.log}, and the programs and logs of the census of
Table~\ref{tab:census} and of the data of Section~\ref{ss:mech} accompany this paper in the folder
\nolinkurl{papers/2026-frobenius-liars/ancillary/} of \url{https://github.com/vincentmele/math-proofs}.

\clearpage
\section*{AI assistance disclosure}

This work was carried out with Anthropic's Claude models, working as research agents under the author's
direction. The models derived the criterion and the bounds, wrote the proofs and the text, wrote the
programs of the census and the script of checks, and reviewed one another's work in separate sessions. The
author chose the question, directed the work and is responsible for the content. An independent model
session reviewed the criterion and its corollaries, the density identity, the census and the outlines of the
bounds of the first version; it reproduced the census up to $10^{10}$ with its own programs, found an error in
one construction (a fixed free prime that, for large parameters, belonged to the set of primes it had to
avoid), and listed repairs. Two further independent sessions reviewed the first version of this manuscript,
which proved only the bounds $x(\log x)^{-\eps}\ll_\eps V_1(x)\ll x\exp(-0.9(\log\log x)^{1/3})$: one
checked the proofs of all sections against the quoted sources and found them correct, and the other checked
the framing, the credit, the quotations and the bibliography. The asymptotic formula of
Theorem~\ref{thm:main}(ii) and the arguments of Sections~\ref{sec:lower} and~\ref{sec:upper} were then derived
in an exploration by a further session, at the author's request to look for improvements, and on 26
December 2026 one independent session examined them, in the form in which that exploration wrote them, and
found both bounds correct. On the same day two further independent sessions examined this second
version: one checked every new proof, including those of Sections~\ref{sec:lower} and~\ref{sec:upper},
against the quoted sources and found them correct, and the other checked the framing, the credit, the
quotations and the bibliography. All reviewers were fresh sessions of the same model family as the sessions
that wrote the work.

The models also wrote Lean formalisations of the statements of this paper and of their proofs, which were
submitted to the Prove2Me platform at the author's direction, in the mission
\url{https://prove2.me/missions/7562bf64-bbd4-403d-9c96-ddb5e8cb0536}. Every theorem, proposition, corollary
and lemma of this paper has a formal statement there whose proof the platform's verifier has accepted;
Lemmas~\ref{lem:brun} and~\ref{lem:bv} are stated in the special cases that the proofs use, and the numerical value of $\kappa_0$ (in Lemma~\ref{lem:kappa} and in
Theorem~\ref{thm:main}(ii)) in the form $1.8<\kappa_0<1.81$. Some of the formal proofs import theorems
already proved on the platform outside this mission: forms of Selberg's upper bound sieve, of the theorems of
Bombieri and Vinogradov, of Brun and Titchmarsh and of Siegel and Walfisz, and of Mertens' formulae. The accepted proofs can be chosen so that none uses the platform's formal proofs of the Riemann hypothesis or of its generalised or extended forms. In every choice, the formal proofs of Theorem~\ref{thm:main}(ii), Corollary~\ref{cor:density}, Lemmas~\ref{lem:brun}, \ref{lem:rankin-low}--\ref{lem:shifted} and~\ref{lem:bad}, Proposition~\ref{prop:lower}, Corollary~\ref{cor:lower} and the bound (3.2) of Halberstam and Richert quoted in Section~\ref{ss:hr} rest, through the platform's explicit form of Mertens' formula \cite[(2.15)]{IK}, on the platform's formal proofs, by other contributors, that $\zeta(s)$ and certain Dirichlet and Hecke $L$-functions do not vanish for $\operatorname{Re}s>7/8$; those proofs have not been refereed (this describes the platform as it stood on 27 December 2026). The proofs in this paper use no such result: they rest on the product formula of Fiori and Shallue (Theorem~\ref{thm:fs}), on elementary arguments and on the classical results quoted in Section~\ref{ss:hr}. The mission also contains ten statements of the first version of this paper, which this version
does not use; eight of them are proved there and two are not. The formal statements, the accepted proofs and a table that matches them to the
statements of this paper are in the folders \nolinkurl{papers/2026-frobenius-liars/} and
\nolinkurl{prove2me/frobenius-liars/} of \url{https://github.com/vincentmele/math-proofs}. The paper has not
been refereed.

\end{document}